\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,mathrsfs,xcolor}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\dmp}{d_{\mathrm{mp}}}
\newcommand{\FP}{\operatorname{FP}}
\newcommand{\IP}{\mathrm{IP}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\cD}{\mathcal D}
\newcommand{\cF}{\mathcal F}
\newcommand{\cL}{\mathcal L}
\newcommand{\cP}{\mathcal P}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\ql}{q\text{-}\lim}
\newcommand{\pl}{p\text{-}\lim}
\newcommand{\law}{\operatorname{law}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\ind}{\perp\!\!\!\perp}
\newcommand{\eps}{\varepsilon}
\newcommand{\bzero}{\boldsymbol 0}
\title{Furstenberg correspondence for countable monoids\\
       and $\mathrm{IP}_r^*$-Szemer\'edi for countably infinite groups}
\author{Sohail Farhangi}
\date{}
\hypersetup{pdftitle={Furstenberg correspondence for countable monoids and IP-r-star-Szemeredi for countably infinite groups},pdfauthor={Sohail Farhangi}}
\begin{document}
\maketitle

\begin{abstract}
We prove a Furstenberg correspondence principle for subsets of a countable monoid $S$ using a new density $\dmp^S$ that is translation invariant in many cases of interest.
The density $\dmp^S$ agrees with left upper Banach density $d^*$ in left amenable monoids and lies between the lower and upper weakly almost periodic contents when a two-sided invariant mean exists for WAP$(S)$.
While $\dmp^S$ is defined on all subsets of $S$, it is finitely subadditive if and only if $S$ is left amenable.

We also answer a question of Bergelson and McCutcheon and prove a Conjecture of Parini by proving the IP$_r^*$-Szemer\'edi Theorem for a countably infinite group $G$. 
More concretely, we show that if $\left\{\left(T_g^i\right)_{g \in G}\right\}_{i = 1}^d$ are cross-commuting measure-preserving actions of $G$ on a standard probability space $(X,\mathcal{B},\mu)$, then for every $A \in \mathcal{B}$ with $\mu(A) = \alpha > 0$, there exists $r = r(\alpha,d)$ for which the set

\[\left\{g \in G\ |\ \mu\left(A\cap T_g^1A\cap T_g^2T_g^1A\cap\cdots\cap T_g^d\cdots T_g^2T_g^1A\right) > 0\right\}\]
is IP$_r^*$ and has positive $\dmp^G$-density.
Using our general Furstenberg correspondence principle, we also give a combinatorial interpretation of the IP$_r^*$-Szemer\'edi Theorem for subsets of $G^d$ with positive $\dmp^{G^d}$-density, mirroring the combinatorial statement of the amenable Szemer\'edi Theorem.
\end{abstract}


\section{Introduction}

For $B\subseteq\N$, the \emph{natural upper density} of $B$ is \[ \overline d(B)=\limsup_{N\to\infty}\frac{|B\cap[1,N]|}{N}. \]
In 1975, Szemer\'edi \cite{Szemeredi1975} proved his seminal theorem stating that every $B\subseteq\N$ of positive natural upper density contains arithmetic progressions of every finite length.
Thus for each $k\ge1$ there are $a,n\in\N$ with $a,a+n,\ldots,a+kn\in B$.

Furstenberg gave an ergodic-theoretic proof in 1977 \cite{Furstenberg1977}.
He associated to $B$ a probability-preserving system and an event $A$ whose measure is $\overline d(B)$.
The set $A$ also has the property that the $n \in \mathbb{N}$ for which $\mu(A\cap T^{-n}A\cap\cdots\cap T^{-nk}A) > 0$ correspond to arithmetic progressions of the form $\{a+in\}_{i = 0}^k$ that are contained in $B$.
This translation between patterns in sets and recurrence in dynamical systems is the \emph{Furstenberg correspondence principle}, and it is what allowed Furstenberg to deduce Szemer\'edi's Theorem as a corollary of what is now known as the Furstenberg multiple recurrence theorem.
The proof and the method it introduced gave rise to ergodic Ramsey theory.
See Furstenberg's monograph \cite{Furstenberg1981} and the account of the proof by Furstenberg, Katznelson and Ornstein \cite{FKO1982}.

\begin{theorem}[Furstenberg correspondence on the naturals]\label{intro:classical}
Let $B\subseteq\N$ have positive natural upper density.
There exist a probability space $(X,\mathcal B,\mu)$, an invertible measure-preserving transformation $T:X\to X$, and an event $A\in\mathcal B$ with $\mu(A)=\overline d(B)$ such that \[ \overline d\left(\bigcap_{j=1}^m(B-n_j)\right) \ \geq\ \mu\left(\bigcap_{j=1}^m T^{-n_j}A\right) \qquad(n_1,\ldots,n_m\in\Z). \]
Here $B-n=\{h\in\N:h+n\in B\}$.
\end{theorem}

The correspondence principle extends naturally to countable amenable groups.
One replaces the intervals $[1,N]$ by a left F{\o}lner sequence and uses upper density along that sequence.
Bergelson discusses this extension in his 1996 survey \cite[p.~56]{Bergelson1996} and states it in his survey on Diophantine problems \cite[Theorem~6.4.17]{Bergelson2000}, his \emph{Handbook of Dynamical Systems} chapter \cite[Theorem~5.8 and Remark~5.9]{Bergelson2006Handbook}, and his ICM survey \cite[Theorem~5.3 and the following remark]{Bergelson2006ICM}.
See also Bergelson, McCutcheon and Zhang \cite{BMZ1997} and Bergelson and McCutcheon \cite[Section~4]{BM} for applications to density patterns in amenable groups.
Bergelson and Ferr\'e Moragues \cite[Theorems~2.3 and~2.8]{BFM2021Ergodic} treat both fixed-sequence density and upper Banach density, obtaining an ergodic model in the latter case.
Their work on uniqueness describes the corresponding symbolic models \cite{BFM2021Uniqueness}.

In a left amenable semigroup (which might not satisfy the strong F\o lner condition), a left invariant mean takes the place of F{\o}lner averages \cite[Theorem~2.1]{BMSemigroup1998}.
Further variants include the locally compact amenable correspondence principle of Bergelson and Furstenberg \cite[Section~1]{BF2009}, the two-sided version of Bergelson, Christopherson, Robertson and Zorin-Kranich \cite[Theorem~1.17 and Section~3]{BCRZ2016}, and the invariant-mean formulation of Bergelson and Leibman for arbitrary discrete amenable groups \cite[Theorem~3.1]{BL2015Cubic}.

For completeness, the model in Theorem~\ref{intro:classical} can be obtained from the shift $R$ on $\{0,1\}^{\Z}$ defined by $(Rz)(h)=z(h+1)$.
Choose $N_i\to\infty$ along which the densities of $B$ converge to $\overline d(B)$.
Average the point masses of $R^h\one_B$ for $1\le h\le N_i$, and take a weak limit.
Its invariance follows because shifting either endpoint of the average by one changes the integral of a bounded test by at most twice its bound divided by $N_i$.
The coordinate event $A=\{z:z(0)=1\}$ has the required mass.
A finite intersection of preimages of $A$ is clopen, and its probability in the finite average is exactly the proportion of $h\in[1,N_i]$ satisfying $h+n_j\in B$ for all $j$.
Passing to the limit gives the inequality.

For an arbitrary countably infinite group an orbit closure can lack an invariant probability.
To formulate correspondence in this setting, we use a density defined by the invariant models compatible with the positive patterns of $B$.
Write $X_B$ for the compact space of sets $C\subseteq G$ such that every finite $F\subseteq C$ has a right translate $Fh\subseteq B$.
The \emph{measure-preserving density} $\dmp^G(B)$ is the largest probability that the identity belongs to $C$ among invariant laws on $X_B$ for the right shifts $C\mapsto Cg^{-1}$.
The empty configuration gives one such law for every $B$.
The space $X_B$ thus provides an invariant model even when the ordinary orbit closure of $B$ carries no invariant probability.

\begin{theorem}[Furstenberg correspondence for countable groups]\label{intro:group-correspondence}
Let $G$ be a countable group and $B\subseteq G$.
There exist a compact metrizable space $X$, a continuous left $G$-action $T=(T_g)_{g\in G}$ on $X$, an ergodic $T$-invariant Borel probability measure $\mu$, and a clopen set $A\subseteq X$ with $\mu(A)=\dmp^G(B)$.
For every nonempty finite $F\subseteq G$, we have \[ \mu\!\left(\bigcap_{g\in F}T_g^{-1}A\right) \le \dmp^G\!\left(\bigcap_{g\in F}g^{-1}B\right). \]
\end{theorem}

Section~\ref{sec:density} develops the theory of this density for a countable monoid $S$.
Theorem~\ref{density:correspondence} gives a single correspondence system that works for all finite patterns, including patterns indexed by homomorphisms.
The density agrees with left upper Banach density $d^*$ when $S$ is left amenable, and lies between the lower and upper weakly almost periodic contents when WAP$(S)$ admits a two-sided invariant mean.
In Section~\ref{ex:free-group} we give four concrete
examples illustrating various properties of $\dmp^{F_2}$ on subsets of the free group on two generators $F_2$.

Let $T_1,\ldots,T_k$ be probability-preserving left actions
of a countably infinite group $G$ on $(X,\mathcal{B},\mu)$,
and let $A\in\mathcal{B}$.
They are \emph{cross-commuting} if $T_i(g)T_j(h)=T_j(h)T_i(g)$ whenever $i\ne j$.
Put
\[
\begin{gathered}
P_0(g)=\id,\quad P_j(g)=T_1(g)\cdots T_j(g),\\
c_A(g)=\mu\!\left(\bigcap_{j=0}^k P_j(g)^{-1}A\right),\quad
N_k(A) = \{g \in G\ |\ c_A(g) > 0\}.
\end{gathered}
\]
Cross-commutation makes each $P_j$ a left action.
When $G=\Z$ and the $T_i$ are copies of the same action $T$, we have $c_A(n) = \mu(A\cap T^{-n}A\cap\cdots\cap T^{-nk}A)$, the quantities that Furstenberg studied in his multiple recurrence theorem \cite{Furstenberg1977}.
In fact, Furstenberg showed that the natural lower density, and hence the natural upper density, of $N_k(A)\cap\mathbb{N}$ is positive whenever $\mu(A) > 0$.

For $g_1,\ldots,g_r\in G$, write \[ \FP(g_1,\ldots,g_r) =\{g_{i_1}\cdots g_{i_s}: 1\le i_1<\cdots<i_s\le r,\ s\ge 1\}. \]
The list may have repetitions.
A set is $\IP_r^*$ if it meets every such finite-products set, and $\IP^*$ if it meets the analogous set of products from every infinite list.

Furstenberg and Katznelson established multiple recurrence for commuting transformations and developed the finite-rank IP form of the theorem \cite{FK1978,FK1985,FK1986}.
Bergelson and McCutcheon \cite{BM} proved the central${}^*$-Roth theorem for two cross-commuting actions of an arbitrary countable group, i.e., that $N_2(A)$ is a central$^*$ set\footnote{We do not define central$^*$ sets since we do not use them in this article.
Nonetheless, we mention that in every countably infinite group $G$, every IP$_r^*$ set is an IP$^*$ set, every IP$^*$ set is a central$^*$ set, and every central$^*$ set is syndetic.} whenever $\mu(A) > 0$.
Austin \cite{Austin} proved what is now known as the amenable Szemer\'edi Theorem and showed that for every $k$ cross-commuting actions of an amenable group $G$ on a probability-preserving system $(X,\mathcal{B},\mu)$, and every $A \in \mathcal{B}$ with $\mu(A) > 0$, we have $d^*(N_k(A)) > 0$. 

In an amenable group, every syndetic set has positive upper Banach density, so the central$^*$-Roth theorem implies the amenable Roth theorem of Austin when $k = 2$.
Bergelson and McCutcheon \cite[Section~5]{BM} asked whether
their central$^*$-Roth theorem could be extended to a
central$^*$-Szemer\'edi Theorem, and also raised the
question of whether stronger IP$^*$ conclusions hold
\cite[footnote~6]{BM}.
Variations of these questions were repeated in the
literature (see \cite[p.~4]{Austin} and
\cite[Section~1.2]{JamneshanPan2025}), and the
IP$^*$-Szemer\'edi version was explicitly conjectured
in \cite[Conjecture~1]{Parini2024}.
Our next result gives a strong answer to the questions of Bergelson and McCutcheon, and the related conjecture of Parini, and is a special case of Theorem~\ref{thm:mixed}.

\begin{theorem}[$\IP_r^*$-Szemer\'edi]\label{thm:main}
For each integer $k\ge1$ and $0<\delta\le1$ there are $r=r(k,\delta)\in\N$ and $\varepsilon=\varepsilon(k,\delta)>0$ with the following property.
If $G$ is countably infinite, $T_1,\ldots,T_k$ are cross-commuting probability-preserving left $G$-actions, and $\mu(A)\ge\delta$, then the set \[ \{g\in G:c_A(g)>\varepsilon\} \] is $\IP_r^*$ and has positive $\dmp^G$-density.
The same $r$ and $\varepsilon$ work for products written in decreasing index order.
\end{theorem}

Applying our generalized Furstenberg correspondence principle yields the following combinatorial version of Szemer\'edi's theorem for subsets of $G^k$.

\begin{corollary}[Szemer\'edi's Theorem for Countable Groups]
\label{cor:CountableGroupSzemeredi}
Let $G$ be a countably infinite group, $k\in\mathbb{N}$,
and $\delta>0$.
There are $r=r(k,\delta)\in\mathbb{N}$ and $\varepsilon = \varepsilon(k,\delta) > 0$ such that if
$B\subseteq G^k$ satisfies $\dmp^{G^k}(B)\geq\delta$,
then the set
\[
\left\{
g\in G \ \middle|\
\dmp^{G^k}\left(
\left\{
(x_1,\ldots,x_k)\in G^k \ \middle|\
\begin{aligned}
\big\{ &(x_1,\ldots,x_k),\\
       &(gx_1,x_2,\ldots,x_k),\\
       &(gx_1,gx_2,x_3,\ldots,x_k),\\
       &\qquad\vdots\\
       &(gx_1,\ldots,gx_k)\big\}\subseteq B
\end{aligned}
\right\}
\right)>\varepsilon
\right\}
\]
is an $\mathrm{IP}_r^*$ set and has positive
$\dmp^G$-density.
\end{corollary}

\noindent\textbf{Organization of the paper:}
In Section~\ref{sec:density}, we develop the theory of measure-preserving density for countable monoids, prove our general Furstenberg correspondence principle, and deduce Corollary~\ref{cor:CountableGroupSzemeredi} from our ergodic recurrence theorem.
In Section~\ref{sec:finite}, we reduce the $\IP_r^*$-Szemer\'edi Theorem to a multiple recurrence statement along arbitrary idempotent ultrafilters.
We then introduce a mixed density and $\IP_r^*$ property and prove Theorem~\ref{thm:mixed}, which strengthens Theorem~\ref{thm:main} by showing how these two notions of largeness interact.
Section~\ref{sec:idempotent-proof} is devoted to the proof of the multiple recurrence statement along idempotent ultrafilters and constitutes the main technical part of the paper.
Finally, in Section~\ref{sec:simplex}, we obtain a quantitative lower bound for the recurrence threshold $\varepsilon$ in Theorem~\ref{thm:main} in terms of the partite simplex removal lemma.\\ \ 

\noindent\textbf{Statement on the use of artificial intelligence:}
The vast majority of the present manuscript was prepared by ChatGPT 6.2 Astra Ultra, including the development of the mathematical proofs and their written exposition.
The author's contribution consisted primarily of directing the mathematical investigation through prompts, determining which results were to be established and included in the manuscript, providing general guidance on the organization and structure of the paper, and editing the introduction.

\section{Measure-preserving density and correspondence}
\label{sec:density}

\subsection{Measure-preserving density on a monoid}
\label{sec:density-definition}

Let $S$ be a countable monoid with identity $e$.
We use identity-preserving homomorphisms throughout.
A left action $R$ of $S$ satisfies $R_sR_t=R_{st}$ and $R_e=\id$.
Its maps can be noninvertible.
An invariant probability $\nu$ satisfies $\nu(R_s^{-1}D)=\nu(D)$ for each measurable set $D$ and $s\in S$.

Identify $2^S$ with the space $\{0,1\}^S$ of indicator functions, with its compact metrizable product topology.
Right multiplication on $S$ defines the following left shift action on $2^S$: \[ R_sC=\{t\in S:ts\in C\}. \]
For example $u\in R_s(R_tC)$ exactly when $(us)t\in C$.
For $F\subseteq S$ finite, write $[F]=\{C:F\subseteq C\}$, and put $E=[\{e\}]$.
The notation $s^{-1}B$ below means the preimage $\{h:sh\in B\}$, defined for any $s\in S$.

\begin{definition}[Hereditary hull and measure-preserving density]\label{density:def}
For $B\subseteq S$, put \[ X_B=\{C\subseteq S:\text{for every finite }F\subseteq C\text{ there is } h\in S\text{ with }Fh\subseteq B\}. \]
Let $\mathcal M_S(X_B)$ be the invariant Borel probability measures for $R$ on $X_B$.
Define \[ \dmp^S(B)=\max_{\nu\in\mathcal M_S(X_B)}\nu(E). \]
We omit $S$ from the superscript when the ambient monoid is clear.
\end{definition}

The hull is hereditary, meaning that $C'\subseteq C\in X_B$ implies $C'\in X_B$.
Its complement is the union of the open cylinders $[F]$ for finite $F$ with no witness $h$.
To see that $R_s X_B\subseteq X_B$, take $F\subseteq R_s C$ finite.
The finite set $Fs$ is in $C$, so $(Fs)h\subseteq B$ for some $h$, giving the witness $sh$ for $F$.
Equivalently, $X_B$ consists of the subsets of points in the orbit closure of $B$.
In one direction a finite pattern of a limit point occurs in a right shift of $B$.
For the converse, choose a right shift of $B$ containing each successive finite subset of $C$ in a finite exhaustion of $C$, and pass to a convergent subsequence.
Thus the definition keeps exactly the finite positive patterns of $B$.

The fixed point $\varnothing$ supplies an invariant probability.
The space of invariant probabilities is compact and convex, and $\nu\mapsto\nu(E)$ is continuous and affine since $E$ is clopen.
In particular the maximum exists, and it is attained by an ergodic measure.
Indeed the maximizing measures form a nonempty compact face of the invariant probabilities.
Take an extreme point of this face.
If a set $D$ is invariant modulo that probability under the preimage of every $R_s$ and has probability strictly between zero and one, conditioning on $D$ and its complement expresses the measure as a nontrivial convex combination of invariant measures.
This contradicts extremality.
This argument applies to actions by endomorphisms.

Invariance gives the same marginal at every coordinate.
\begin{equation}\label{density:marginals} \nu\{C:s\in C\}=\nu(R_s^{-1}E)=\nu(E)\qquad(s\in S). \end{equation}
Monotonicity of the hull gives monotonicity of $\dmp$.
We have $\dmp(\varnothing)=0$ and $\dmp(S)=1$.
Also $\dmp(B)=1$ exactly when $B$ is \emph{right thick} in the convention that every finite $F\subseteq S$ has $Fh\subseteq B$.
In fact, a law with identity marginal one has every coordinate in $C$ almost surely by \eqref{density:marginals}.
Countability gives $C=S$ almost surely.
Conversely, the point $S$ belongs to $X_B$ when $B$ is right thick and its point mass is invariant.

\begin{proposition}[Translation properties]\label{density:translations}
For every $s\in S$ and $B\subseteq S$, \[ \dmp^S(Bs)\ge \dmp^S(B),\qquad \dmp^S(s^{-1}B)\ge\dmp^S(B). \]
Both inequalities are equalities for a unit $s$.
In particular, on a group the density is invariant under left and right translation.
\end{proposition}

\begin{proof}
If $Fh\subseteq B$ then $F(hs)\subseteq Bs$, so $X_B\subseteq X_{Bs}$.
To prove the second inequality use the map $C\mapsto\{t:st\in C\}$ on $X_B$.
It commutes with the right shifts, lands in $X_{s^{-1}B}$ by applying the hull condition to $sF$, and gives the identity coordinate the former $s$-coordinate marginal.
If $s$ is a unit, the inequalities applied with its inverse give the reverse bounds.
\end{proof}

\begin{proposition}[Maximality of the density]\label{density:canonical}
Let $B\subseteq S$ and let $(Z,\nu,U)$ be a probability-preserving left $S$-system with an event $A$.
Suppose that for each nonempty finite $F\subseteq S$, \begin{equation}\label{density:compatibility} \nu\!\left(\bigcap_{s\in F}U_s^{-1}A\right)>0 \quad\Longrightarrow\quad \bigcap_{s\in F}s^{-1}B\ne\varnothing. \end{equation}
Then $\nu(A)\le\dmp^S(B)$.
Consequently any set function $d$ with $d(\varnothing)=0$ that admits a correspondence with event mass at least $d(B)$ and the same finite intersection inequalities as Theorem~\ref{density:correspondence} satisfies $d(B)\le\dmp^S(B)$.
\end{proposition}

\begin{proof}
For each $z$ record the name $C_z=\{s:U_s z\in A\}$.
Measurability follows coordinate by coordinate.
The left action property gives $C_{U_t z}=R_t C_z$.
The name law is therefore invariant and gives the identity coordinate mass $\nu(A)$.
For every finite $F$ with no right translate in $B$, condition \eqref{density:compatibility} gives zero mass to $[F]$.
There are countably many such cylinders, so the name law is supported on $X_B$.
The stated correspondence for $d$ implies \eqref{density:compatibility} since an empty intersection on the right has $d$-value zero.
\end{proof}

\subsection{The homomorphism form of Furstenberg correspondence}
\label{sec:density-correspondence}

\begin{theorem}[Furstenberg correspondence for countable monoids]
\label{density:correspondence}
Let $S$ be a countable monoid and $B\subseteq S$.
There exist a compact metrizable space $X$, a continuous left $S$-action $T$, an ergodic invariant Borel probability $\mu$, and a clopen set $A\subseteq X$ with $\mu(A)=\dmp^S(B)$.
For every monoid $P$, every homomorphism $\phi:P\to S$, and every finite $F\subseteq P$, \begin{equation}\label{density:corr-ineq} \mu\!\left(\bigcap_{p\in F}T_{\phi(p)}^{-1}A\right) \ \le\ \dmp^S\!\left(\bigcap_{p\in F}\phi(p)^{-1}B\right). \end{equation}
The same $S$-system works for all $P,\phi,F$.
In particular the event on the left can be read in the probability-preserving $P$-action $p\mapsto T_{\phi(p)}$.
\end{theorem}

\begin{proof}
Take $X=X_B$, $T=R$, $A=E$, and take an ergodic maximizing probability $\mu$ from Section~\ref{sec:density-definition}.
Let $D=\phi(F)$.
Write $B_D=\{h:Dh\subseteq B\}$.
If $C\in X_B$, use the configuration \[ \Phi_D(C)=\{h:Dh\subseteq C\}. \]
It records the base points of the pattern $D$ in $C$.
The map is continuous because each coordinate depends on finitely many coordinates of $C$.
To check equivariance, note that $h\in\Phi_D(R_s C)$ exactly when $Dhs\subseteq C$, equivalently $hs\in\Phi_D(C)$.
It also lands in $X_{B_D}$.
Indeed, for $L\subseteq\Phi_D(C)$ finite, $DL\subseteq C$.
A witness $t$ with $DLt\subseteq B$ places $Lt$ inside $B_D$.
No cancellation is used in these steps.

The image measure $(\Phi_D)_*\mu$ on $X_{B_D}$ is invariant.
Its identity marginal is \[ (\Phi_D)_*\mu(E)=\mu\{C:D\subseteq C\} =\mu\!\left(\bigcap_{s\in D}R_s^{-1}E\right). \]
As $B_D=\bigcap_{p\in F}\phi(p)^{-1}B$, the definition of $\dmp^S(B_D)$ gives \eqref{density:corr-ineq}.
\end{proof}

The restriction $p\mapsto T_{\phi(p)}$ can fail to be ergodic if the image of $\phi$ is small.
Ergodicity in the theorem concerns the original $S$-action.
The density on the right is also computed in $S$, where the pattern base points live.

\subsubsection{Cumulative patterns and corners}\label{sec:applications}

There are two densities in Corollary~\ref{cor:CountableGroupSzemeredi}.
For fixed $g$ we measure the set of base points of a corner in $G^k$.
We then measure, in $G$, the set of parameters for which the first density exceeds a uniform positive threshold.
We prove the corollary in a form that gives uniform lower bounds at both steps.

Let $S$ be a countable monoid, let $G$ be a countably infinite group, and let $\theta:G^k\to S$ be a homomorphism.
For $0\le j\le k$ put
\[
 v_j(g)=(\underbrace{g,\ldots,g}_{j},\underbrace{e,\ldots,e}_{k-j}),
 \qquad u_j(g)=\theta(v_j(g)).
\]
For $B\subseteq S$ and $t\ge0$ write
\[
 B_g=\bigcap_{j=0}^k u_j(g)^{-1}B,\qquad
 N_t(B,\theta)=\{g\in G:\dmp^S(B_g)>t\}.
\]

\begin{corollary}[Cumulative patterns]\label{main:combinatorial}
For each $k\ge1$ and $0<\delta\le1$ there are $r\in\N$ and $\varepsilon,\eta>0$, depending only on $k,\delta$, such that whenever $\dmp^S(B)\ge\delta$,
\[
 N_\varepsilon(B,\theta)\ \text{is }\IP_r^*
 \qquad\text{and}\qquad
 \dmp^G\bigl(N_\varepsilon(B,\theta)\bigr)\ge\eta.
\]
These assertions hold for both orders of products and also with $N_0(B,\theta)$ in place of $N_\varepsilon(B,\theta)$.
\end{corollary}

\begin{proof}
Take the system and event $A$ of Theorem~\ref{density:correspondence} for $B$.
Restrict $T\circ\theta$ to the $k$ coordinate copies of $G$ to obtain actions $T_1,\ldots,T_k$.
Distinct coordinate subgroups commute, and the image of $g^{-1}$ acts as the inverse of the image of $g$.
Thus these are cross-commuting probability-preserving group actions with $P_j(g)=T_{u_j(g)}$.
Applying \eqref{density:corr-ineq} to $\theta$ and $\{v_0(g),\ldots,v_k(g)\}$ gives
\begin{equation}\label{eq:pattern-domination}
 c_A(g)=\mu\!\left(\bigcap_{j=0}^k T_{u_j(g)}^{-1}A\right)
 \le \dmp^S(B_g).
\end{equation}
Since $\mu(A)=\dmp^S(B)\ge\delta$, Theorem~\ref{thm:mixed} below gives both conclusions for $\{g:c_A(g)>\varepsilon\}$.
They pass to its supersets $N_\varepsilon(B,\theta)$ and $N_0(B,\theta)$ by monotonicity.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:CountableGroupSzemeredi}]
Take $S=G^k$ and $\theta=\id_{G^k}$.
Then $B_g$ consists precisely of the $x=(x_1,\ldots,x_k)$ for which
\[
 (x_1,\ldots,x_k),\quad (gx_1,x_2,\ldots,x_k),\quad
 \ldots,\quad (gx_1,\ldots,gx_k)
\]
all belong to $B$.
The parameter set in the introduction is therefore
$N_\varepsilon(B,\id_{G^k})$, where $\varepsilon$ is chosen
as in Corollary~\ref{main:combinatorial}, and that
corollary applies.
For $\delta>1$ the assertion is vacuous.
\end{proof}

When $g\ne e$ the $k+1$ vertices of the corner are distinct.
One can avoid any prescribed finite $D\subseteq G$ by choosing a list of length $r$ whose nonempty increasing products miss $D$.
At each step exclude the finitely many $h$ with $ph\in D$ for some earlier product $p$ or $p=e$.
Corollary~\ref{main:combinatorial} therefore gives infinitely many nonidentity parameters.
For $S=G=\Z$ and $\theta(g_1,\ldots,g_k)=g_1+\cdots+g_k$ the same argument gives arithmetic progressions.

\subsection{Agreement with left upper Banach density}
\label{sec:density-amenable}

A monoid $S$ is \emph{left amenable} if there is a positive normalized linear functional $M$ on $\ell^\infty(S)$ with $M(h\mapsto f(sh))=M(f)$ for all $s\in S$.
For such $S$ define its left upper Banach density by \[ d^*_{\mathrm L}(B)=\sup_M M(\one_B), \] where the supremum is over the left invariant means.
This is the invariant-mean formulation of Banach density for left amenable semigroups \cite{HindmanStraussDensity,GlasscockHindmanStrauss2025}.
In groups it agrees with the usual left F{\o}lner sequence formulation.
In a general monoid multiplication can collapse points of a finite set.
We will use finite probability weights to handle these collisions.

\begin{theorem}\label{density:amenable}
If $S$ is a countable left amenable monoid, then for every $B\subseteq S$, \[ \dmp^S(B)=d^*_{\mathrm L}(B). \]
\end{theorem}

\begin{proof}
Let $M$ be a left invariant mean.
The map \[ f\longmapsto M(h\mapsto f(R_hB))\qquad(f\in C(X_B)) \] is a positive normalized functional.
The Riesz representation theorem gives a Borel probability $\nu$ on $X_B$.
Invariance follows from $R_s R_h B=R_{sh}B$.
As $e\in R_hB$ precisely when $h\in B$, we have $\nu(E)=M(\one_B)$.
Taking the supremum over $M$ gives $d^*_{\mathrm L}(B)\le\dmp^S(B)$.

For the reverse inequality, write $L_s(h)=sh$ on $S$.
Left amenability gives a sequence $(\lambda_n)$ of finitely supported probability weights with \begin{equation}\label{density:reiter} \|(L_s)_*\lambda_n-\lambda_n\|_1\longrightarrow 0 \qquad(s\in S). \end{equation}
Here is the argument, often called the finite-mean form of amenability \cite{Day1957,Namioka1964}.
Fix a finite $K\subseteq S$.
The vectors $\big(\delta_{sh}-\delta_h\big)_{s\in K}$ for $h\in S$ lie in the product of $|K|$ copies of $\ell^1(S)$.
If zero were outside the norm closure of their convex hull, separation would give bounded real functions $f_s$ and $\eta>0$ such that \[ \sum_{s\in K}\big(f_s(sh)-f_s(h)\big)\ge\eta \qquad(h\in S). \]
Applying a left invariant mean gives $0\ge\eta$.
Thus probabilities with finite support make the sum of the norms in \eqref{density:reiter} arbitrarily small on $K$.
Exhaust $S$ by finite sets to obtain the sequence.

Let $\nu\in\mathcal M_S(X_B)$ have $\nu(E)=\alpha$.
The $\nu$-expectation of $\sum_{t\in S}\lambda_n(t)\one_C(t)$ is $\alpha$ by \eqref{density:marginals}.
Choose $C_n\in X_B$ with this sum at least $\alpha$.
The sum has finite range, so some configuration indeed attains at least its expectation.
Then choose $h_n$ with $(C_n\cap\operatorname{supp}\lambda_n)h_n\subseteq B$.
Push $\lambda_n$ forward under $t\mapsto th_n$, obtaining $\lambda'_n$.
It assigns mass at least $\alpha$ to $B$.
Since this right multiplication commutes with all $L_s$, the left invariance errors of $\lambda'_n$ are at most those of $\lambda_n$.
Here pushforward adds the weights when points merge and is a contraction in $\ell^1$.
A weak-* cluster point of $(\lambda'_n)$ as functionals on $\ell^\infty(S)$ is a left invariant mean assigning at least $\alpha$ to $B$.
Maximizing over $\nu$ proves the result.
\end{proof}

For a countable amenable group one may use uniform weights on a left F{\o}lner sequence $(F_n)$ in this proof \cite{Folner1955}.
The sets $F_nh_n$ are again a left F{\o}lner sequence and right translation preserves their cardinalities.
This gives sets with proportion of $B$ at least $\alpha$.
In the converse direction, a weak-* cluster point along a subsequence realizing the upper limit of the proportions is an invariant mean.
Hence $d^*_{\mathrm L}$ is the supremum of the upper limits along left F{\o}lner sequences.
Glasscock, Hindman and Strauss \cite{GlasscockHindmanStrauss2025} compare the counting and invariant-mean versions under the Strong F{\o}lner Condition on semigroups.

\subsubsection{\texorpdfstring{$\dmp^S$ is finitely subadditive if and only if $S$ is left amenable}{Measure-preserving density is finitely subadditive if and only if S is left amenable}}\label{sec:null-cover}

For a monoid $S$ we say that $B\subseteq S$ is \emph{left $2$-syndetic} if $S=s_1^{-1}B\cup s_2^{-1}B$ for some $s_1,s_2\in S$.
Here $s^{-1}B=\{t\in S:st\in B\}$, as in Section~\ref{sec:density-definition}.
If $S$ is left amenable, every left invariant mean gives such a $B$ mass at least $1/2$, so $\dmp^S(B)\ge1/2$.

\begin{theorem}[Amenability dichotomy]\label{density:dichotomy}
Let $S$ be a countable monoid.
If $S$ is not left amenable, there exist $a\in S$ and $B\subseteq S$ such that
\[
 S=B\cup a^{-1}B,\qquad
 \dmp^S(B)=\dmp^S(S\setminus B)=0.
\]
Consequently, $\dmp^S$ is finitely subadditive if and only if $S$ is left amenable.
\end{theorem}

For a group $S=G$, Proposition~\ref{density:translations} also gives $\dmp^S(a^{-1}B)=0$, and the cover can be written $G=B\cup gB$ with $g=a^{-1}$.
In a general monoid we only know that $\dmp^S(a^{-1}B)\ge\dmp^S(B)$.
We therefore prove directly that the complement of $B$ has density zero.

\begin{proof}
The amenable implication follows from Theorem~\ref{density:amenable}, since each left invariant mean is finitely additive and the supremum of these means on sets is finitely subadditive.
Suppose henceforth that $S$ is not left amenable.
We use Day's affine fixed-point approach to amenability \cite{Day1961} and a concentration argument from Furstenberg's boundary theory \cite{Furstenberg1963}.
We give the details for actions by possibly noninvertible maps.

\emph{A compact convex action.}
The space of means on $\ell^\infty(S;\mathbb R)$ is weak-$*$ compact.
Since no mean is left invariant, finitely many of the equations $m(\lambda_s f)=m(f)$ already have no common solution, where $(\lambda_s f)(t)=f(st)$.
Let $\mathcal V$ be the closed real linear span of the constants and all left translates of the finitely many functions in these equations.
It is separable by countability of $S$ and stable under every $\lambda_s$.
Let $K$ be the set of restrictions of all means to $\mathcal V$, with its weak-$*$ topology.
It is compact, metrizable and convex.
The formula
\[
 (T_s x)(f)=x(\lambda_s f)\qquad(x\in K,\ f\in\mathcal V)
\]
defines a continuous affine left action on $K$, since $\lambda_t\lambda_s=\lambda_{st}$ and composing a mean with $\lambda_s$ gives another mean.
A common fixed point would solve the chosen finite system of equations, so none exists.

By compactness and the chain intersection property, choose a minimal nonempty closed convex subset $Q\subseteq K$ satisfying $T_sQ\subseteq Q$ for every $s\in S$.
For each $x\in Q$ the closed convex hull of $\{T_sx:s\in S\}$ is all of $Q$.
The set $Q$ has at least two points and hence at least two extreme points by the Krein--Milman theorem.

We claim that for every Borel probability $\sigma$ on $Q$ and every extreme point $v$ of $Q$, some sequence $(s_n)$ satisfies
\begin{equation}\label{eq:boundary-concentration}
 (T_{s_n})_*\sigma\longrightarrow\delta_v.
\end{equation}
Let $x$ be the barycenter of $\sigma$, given by $x(f)=\int_Q y(f)\,d\sigma(y)$.
It belongs to $Q$ by approximation with finite convex combinations.
Approximate $v$ by finite convex combinations of points $T_sx$ and take a weak limit of the corresponding finitely supported probabilities along a subsequence.
This limit has barycenter $v$ and is supported on the orbit closure of $x$.
The only probability on $Q$ with barycenter $v$ is $\delta_v$.
Indeed, if some evaluation $y\mapsto y(f)$ were not almost surely constant, splitting its distribution at a level with positive mass on each side would express $v$ as a proper convex combination of two distinct conditional barycenters.
Since $\mathcal V$ is separable, countably many such evaluations separate the points of $Q$, so the probability is concentrated at $v$.
Thus $v$ belongs to the orbit closure of $x$, so choose $T_{s_n}x\to v$.
By affinity, every weak limit of the translated probabilities along a subsequence has barycenter $v$ and hence equals $\delta_v$, proving \eqref{eq:boundary-concentration}.

\emph{Null return sets.}
Fix $x_0\in Q$.
For a closed set $A\subseteq Q$ which misses some extreme point $v$, let
\[
 B_A=\{t\in S:T_t x_0\in A\}.
\]
We show that $\dmp^S(B_A)=0$.
Consider the closed relation
\[
 L=\{(C,x)\in X_{B_A}\times Q:T_t x\in A\text{ for every }t\in C\}.
\]
It projects onto $X_{B_A}$.
Indeed, for every finite $F\subseteq C$ choose $h$ with $Fh\subseteq B_A$.
Then $T_hx_0$ meets all the constraints indexed by $F$, and compactness gives a common solution.
Moreover $(R_s\times T_s)L\subseteq L$, since $t\in R_s C$ implies $ts\in C$.

Let $\nu$ be any invariant probability on $X_{B_A}$.
Lift $\nu$ to a probability on $L$ by approximating it by finite atomic probabilities, lifting each atom and taking a weak limit.
Apply \eqref{eq:boundary-concentration} to the second marginal of this lift, with the extreme point $v$ missed by $A$.
Under the corresponding diagonal translations the first marginal remains $\nu$.
A subsequential limit is therefore $\nu\otimes\delta_v$ and is supported on $L$.
Since $T_e v=v\notin A$, we must have $\nu(E)=0$, as claimed.

\emph{The cover.}
Choose distinct extreme points $v,w\in Q$ and choose $a\in S$ with $T_a v\ne v$.
By continuity there is an open neighbourhood $U$ of $v$ with
\[
 U\cap T_a U=\varnothing,\qquad w\notin\overline U.
\]
Indeed, take disjoint neighbourhoods of $v$ and $T_av$, shrink the first to have closure missing $w$, and intersect it with the preimage of the second under $T_a$.
Set $B=B_{Q\setminus U}$.
If $t\notin B$, then $T_tx_0\in U$ and $T_{at}x_0\in T_aU\subseteq Q\setminus U$, so $at\in B$.
This proves $S=B\cup a^{-1}B$.
The closed set $Q\setminus U$ misses $v$, and $\overline U$ misses $w$.
The preceding argument therefore gives
\[
 \dmp^S(B)=0,\qquad
 \dmp^S(S\setminus B)\le\dmp^S(B_{\overline U})=0.
\]
Since $\dmp^S(S)=1$, finite subadditivity fails.
\end{proof}

\subsection{Pullbacks under monoid homomorphisms}
\label{sec:density-homomorphisms}

For a homomorphism $\pi:S\to H$, its pullback of a set $B\subseteq H$ only depends on $B\cap\pi(S)$.
Thus in analyzing pullbacks we can use the monoid $\pi(S)$ as target and assume surjectivity.
The inequality below always holds.
Equality requires further structure, and the example after the proof explains the obstruction.

\begin{proposition}[Pullback of density]\label{density:pullback}
Let $\pi:S\to H$ be a surjective homomorphism of countable monoids.
For every $B\subseteq H$, \[ \dmp^S(\pi^{-1}B)\ge\dmp^H(B). \]
Equality holds if any two principal right ideals $hH,tH$ intersect.
In particular equality holds if $H$ is a group or if $H$ is left amenable.
\end{proposition}

\begin{proof}
For $C\in X_B$, the set $\pi^{-1}C$ belongs to $X_{\pi^{-1}B}$.
In fact, given $F\subseteq\pi^{-1}C$ finite, first choose $u\in H$ with $\pi(F)u\subseteq B$, and then lift $u$ to $v\in S$.
Now $Fv\subseteq\pi^{-1}B$.
The map $C\mapsto\pi^{-1}C$ intertwines the shifts $R_{\pi(s)}$ and $R_s$, and preserves the membership of the identity.
The pullback inequality follows by pushing forward a maximizing law.

For the other direction take an invariant law $\nu$ on $X_{\pi^{-1}B}$.
The image map $D(C)=\pi(C)$ is Borel by countability.
It lands in $X_B$ because one can lift each member of a finite pattern in $\pi(C)$ to a member of $C$ and project a witness.
The map satisfies \[ D(R_s C)\subseteq R_{\pi(s)}D(C). \]
Indeed, $y= \pi(x)$ with $xs\in C$ implies $y\pi(s)\in D(C)$.
Let $\eta=D_*\nu$, and set $\eta_t=(R_t)_*\eta$ for $t\in H$.
Because the law of $R_s C$ is $\nu$, the inclusion gives $\eta([F])\le\eta_t([F])$ for every finite $F\subseteq H$ and $t\in H$.
The same inequality holds against each increasing test, meaning a function that increases under inclusion of configurations.

Order $H$ by right divisibility, so $t\preceq v$ if $v=tu$ for some $u$.
The intersection hypothesis makes this a directed preorder.
Right shift maps preserve inclusion, hence $\eta_t([F])\le\eta_{tu}([F])$.
These increasing cylinder probabilities converge along the directed set.
They determine all finite-dimensional distributions by inclusion--exclusion, so $(\eta_t)$ has a unique weak limit $\eta_\infty$.
For fixed $s\in H$, the map $t\mapsto st$ preserves the order and is cofinal: given $v$, some $st$ lies in $sH\cap vH$.
Hence $(R_s)_*\eta_t=\eta_{st}$ converges to the same limit, and $\eta_\infty$ is invariant.
Its identity marginal is at least $\eta(E)\ge\nu(E)$.
Maximizing over $\nu$ proves the reverse inequality.
If $H$ is left amenable, a left invariant mean assigns mass one to $sH$ since the preimage of $sH$ under $L_s$ is all of $H$.
Two such right ideals therefore intersect.
\end{proof}

\begin{example}[Strict inequality for a monoid quotient]\label{ex:monoid-quotient}
Let $S$ be the free monoid on $a,c,d$, and let $\pi:S\to H$ impose the relation $ac=c$.
There is a set $B\subseteq H$ such that \[ \dmp^H(B)=0,\qquad \dmp^S(\pi^{-1}B)=\frac12. \]
\end{example}

\begin{proof}
On the one-sided binary space $Y=\{0,1\}^{\{0,1,2,\ldots\}}$ with fair product measure, let $a$ flip bit zero, let $c$ act as the identity, and let $d$ shift left.
All three maps preserve the measure and define a left $S$-action $U$.
Write $A=\{x:x_0=1\}$.
Fix a binary sequence $z$ whose forward shift orbit is dense, for example a concatenation of all finite binary words.
Set $B=\{\pi(w): (U_w z)_0=1\}$.

For any $x\in Y$, take $F$ finite inside $\{w:U_w x\in A\}$.
The tests defining these memberships are continuous and take values in $\{0,1\}$.
Choose $n$ so that $U_{d^n}z$ satisfies all of them.
Then $F d^n\subseteq\pi^{-1}B$.
Hence the names for $A$ give an invariant law on $X_{\pi^{-1}B}$ with identity marginal $1/2$.

Use the letters $a,c,d$ also for their images in $H$.
We next check that $\{d,ad\}$ has no right translate in $B$.
Normal forms in $H$ are obtained by replacing $ac$ by $c$ until no such pair remains.
These replacements shorten the word.
Two distinct occurrences of $ac$ are disjoint, so either order of two available replacements has a common successor.
Induction on length gives a unique reduced word.
The number of $d$'s is unchanged.
If a word represents $dh$ it begins with $d$; if it represents $adh$ it begins with $ad$.
Indeed the first $d$ survives in all reductions, and any $c$ before it would also survive.
Without a $c$ the preceding prefix of $a$'s stays intact.
For any suffix $v$, bit $j\ge1$ of $U_v z$ is $z_{j+\#_d(v)}$, where $\#_d(v)$ is the number of $d$'s in $v$.
This follows by composing the three generator maps.
Thus a lift $dv$ of $dh$ reads $z_{1+\#_d(h)}$ in bit zero, while a lift $adv'$ of $adh$ reads its complement.
Exactly one of $dh,adh$ belongs to $B$.
The same forbidden pair bounds each common coordinate marginal on $X_{\pi^{-1}B}$ by $1/2$.

On $H$, any invariant law on $X_B$ has $\one_C(e)=\one_C(a)$ almost surely, since the corresponding coordinates of $R_c C$ are equal by $ac=c$.
Invariance under $R_d$ then gives $\one_C(d)=\one_C(ad)$ almost surely.
The forbidden pair forces both of these coordinates to vanish.
By \eqref{density:marginals} the identity marginal is zero.
\end{proof}

\subsection{Comparison with weakly almost periodic content}
\label{sec:density-wap}

There is another way to assign a size to subsets of many nonamenable monoids.
It uses invariant means on the algebra of weakly almost periodic functions.
We compare its lower and upper contents with the measure-preserving density.

For $s,x\in S$ and $f\in\ell^\infty(S)$, set \[ (\lambda_s f)(x)=f(sx),\qquad (\rho_s f)(x)=f(xs). \]
A bounded function $f$ is \emph{weakly almost periodic} if its right translates $\{\rho_s f:s\in S\}$ have compact closure in the weak topology of $\ell^\infty(S)$.
Equivalently, its left translates $\{\lambda_s f:s\in S\}$ have weakly compact closure.
The space $\operatorname{WAP}(S)$ is a translation-invariant, uniformly closed unital algebra, closed under complex conjugation.
These standard properties also follow from Grothendieck's double-limit criterion applied to the values $f(s_i t_j)$.
See \cite{BerglundJunghennMilnes1989} and \cite[pp.~1--19]{Burckel1970}.

Suppose $\operatorname{WAP}(S)$ has a two-sided invariant mean $m$.
Thus $m$ is positive, $m(\one)=1$, and \[ m(\lambda_s f)=m(f)=m(\rho_s f)\quad(s\in S). \]
For a group this assumption is automatic by Ryll-Nardzewski's theorem \cite[Theorem~III.A.2]{EllisNerurkar1989}.
For $B\subseteq S$ define \begin{align*} \underline{\operatorname{wap}}_S(B) &=\sup\{m(f): f\in\operatorname{WAP}(S),\ f\text{ real},\ f\le\one_B\},\\ \overline{\operatorname{wap}}_S(B) &=\inf\{m(f): f\in\operatorname{WAP}(S),\ f\text{ real},\ f\ge\one_B\}. \end{align*}
Both quantities lie in $[0,1]$, and $\overline{\operatorname{wap}}_S(B)= 1-\underline{\operatorname{wap}}_S(S\setminus B)$ by replacing a majorant $f$ by the minorant $1-f$.

\begin{proposition}\label{prop:wap-bounds}
Let $S$ be a countable monoid whose weakly almost periodic functions admit a two-sided invariant mean.
For every $B\subseteq S$, \[ \underline{\operatorname{wap}}_S(B) \le \dmp^S(B) \le \overline{\operatorname{wap}}_S(B). \]
In particular $\dmp^S(B)=m(\one_B)$ whenever $\one_B\in\operatorname{WAP}(S)$.
\end{proposition}

\begin{proof}
First fix a real $f\in\operatorname{WAP}(S)$ such that $f\le\one_B$.
Let $K$ be the weak closure of $\{\rho_t f:t\in S\}$.
It is compact, and evaluations at elements of $S$ separate its points.
The topology on $K$ therefore agrees with the coordinatewise topology.
The operators $\rho_s$ give a continuous left action on $K$, since each $\rho_s$ is a bounded linear map, $\rho_s\rho_t=\rho_{st}$, and $K$ is invariant under every $\rho_s$.

For $u\in C(K)$, the function $t\mapsto u(\rho_t f)$ belongs to $\operatorname{WAP}(S)$.
Indeed, for the evaluation $u(v)=v(x)$ it is just $\lambda_x f$.
The coordinate evaluations and the constants generate a uniformly dense subalgebra of $C(K)$ by Stone--Weierstrass.
Use the algebra and uniform closure properties of $\operatorname{WAP}(S)$ to obtain the assertion for all $u$.
Consequently \[ u\longmapsto m\big(t\mapsto u(\rho_t f)\big) \] is a positive normalized functional on $C(K)$, and the Riesz representation theorem gives a Borel probability $\nu$ on $K$.
Replacing $u$ by $u\circ\rho_s$ replaces the function of $t$ by its left translate by $s$.
Left invariance of $m$ therefore implies that $\nu$ is invariant under the action of $S$.

For $v\in K$, let $C_v=\{x:v(x)>0\}$.
Given a finite $F\subseteq C_v$, a translate $\rho_t f$ sufficiently close to $v$ on $F$ is positive on every element of $F$.
Then $Ft\subseteq B$, so $C_v$ is in the hereditary hull $X_B$.
The map $v\mapsto C_v$ is Borel, and $C_{\rho_s v}= \{x:xs\in C_v\}$.
Its pushforward of $\nu$ is thus an invariant probability on $X_B$.
Every $v\in K$ satisfies $v(e)\le1$, and $v(e)\le\one_{\{v(e)>0\}}$.
Hence \[ \dmp^S(B)\ge \nu\{v:e\in C_v\} \ge \int_K v(e)\,d\nu(v)=m(f). \]
Taking the supremum over the minorants proves the first inequality.

For the second inequality take a real $f\in\operatorname{WAP}(S)$ with $f\ge\one_B$.
We first show that the constant $m(f)\one$ is a uniform limit of finite convex combinations of $\lambda_s f$.
Let $K_{\rm L}$ be the weakly closed convex hull of the left translates.
It is weakly compact by the theorem on closed convex hulls of weakly compact sets.
For a finite $D\subseteq S$, the image of $K_{\rm L}$ under evaluation on $D$ is the closed convex hull of the vectors $(f(sx))_{x\in D}$.
This image contains $(m(f))_{x\in D}$.
To see this, for any real coefficients $(c_x)_{x\in D}$ use the right invariance and positivity of $m$ to get \[ \sum_{x\in D} c_x m(f) =m\left(\sum_{x\in D}c_x\rho_x f\right) \le \sup_{s\in S}\sum_{x\in D} c_x f(sx). \]
Finite-dimensional separation gives the desired inclusion.
Compactness of $K_{\rm L}$, applied to all finite coordinate constraints, gives $m(f)\one\in K_{\rm L}$.
The weak and norm closures of a convex set agree by Hahn--Banach.
This proves the uniform approximation assertion.

Fix $\eta>0$ and choose $s_1,\ldots,s_n\in S$ and weights $p_i\ge0$, $\sum_i p_i=1$, with \[ \sup_{t\in S}\sum_{i=1}^n p_i f(s_i t) \le m(f)+\eta . \]
If $C\in X_B$, choose $t$ witnessing that the finite set $C\cap\{s_1,\ldots,s_n\}$ right-translates into $B$.
For each $i$ with $s_i\in C$ we have $f(s_i t)\ge1$, and for all other $i$ we still have $f(s_i t)\ge0$.
Therefore $\sum_i p_i\one_C(s_i)\le m(f)+\eta$.
Integrating against any invariant probability on $X_B$ turns the left side into its mass at the identity cylinder, because all one-coordinate marginals agree.
Now maximize over the invariant probabilities, let $\eta\downarrow0$, and take the infimum over the majorants $f$.
\end{proof}

The convex-hull argument also gives uniqueness of the invariant mean.
For an arbitrary real $f\in\operatorname{WAP}(S)$, the convex averages of the left translates have $m'$-value $m'(f)$ for any left invariant mean $m'$.
Since some such averages converge uniformly to $m(f)\one$, continuity gives $m'(f)=m(f)$.

A useful extreme case occurs when $S\setminus B$ contains a left translate of every finite subset of $S$.
For $f\le\one_B$ in the definition of the lower content, each finite list of constraints $v(x)\le0$ is realized by some left translate of $f$.
Weak compactness gives a single $v\le0$ in the weak closure of the left translates.
Since $m$ is a bounded linear functional on $\operatorname{WAP}(S)$, it is weakly continuous there.
Here the weak topology in the subspace agrees with the inherited weak topology by Hahn--Banach.
Hence $m(f)=m(v)\le0$.
The zero minorant gives $\underline{\operatorname{wap}}_S(B)=0$.
The same argument with right translates gives this conclusion if $S\setminus B$ contains a right translate of every finite subset of $S$.

\subsection{The nonparadoxical density of Bj\"orklund and Fish}\label{sec:nonparadoxical}

Let $G$ be a countably infinite group.
For $D\subseteq G$, Bj\"orklund and Fish \cite[Sections~1.7 and~6.1.1 of the preprint]{BjorklundFish2015} consider the \emph{Bebutov algebra} $\mathcal B_D$, the unital $C^*$-subalgebra of $\ell^\infty(G)$ generated by the functions $h\mapsto\one_D(sh)$, $s\in G$.
Their \emph{nonparadoxical density} is
\[
 d_{\mathrm{np}}^*(D)=\sup\{m(\one_D): m\text{ is a mean on }\ell^\infty(G)
 \text{ whose restriction to }\mathcal B_D\text{ is left invariant}\}.
\]
We give this quantity the value zero when there is no such mean.
In their terminology, $D$ is \emph{strongly non-paradoxical} if such a mean gives $D$ positive mass.
Equivalently one can take the supremum over left invariant states on $\mathcal B_D$, since each state extends to a mean on $\ell^\infty(G)$ by Hahn--Banach.

Write $Y_D=\overline{\{R_hD:h\in G\}}$ for the ordinary orbit closure.
The map $f\mapsto(h\mapsto f(R_hD))$ is an isometric $*$-homomorphism from $C(Y_D)$ onto $\mathcal B_D$.
Indeed, the orbit is dense, and the coordinate functions generate $C(Y_D)$ by Stone--Weierstrass and map to the indicated translates of $\one_D$.
Since $R_sR_hD=R_{sh}D$, the map intertwines composition with $R_s$ and left translation by $s$.
The Riesz representation theorem therefore gives
\[
 d_{\mathrm{np}}^*(D)=\max_{\nu\in\mathcal M_G(Y_D)}\nu(E)
\]
whenever $\mathcal M_G(Y_D)$ is nonempty.
Passing from $Y_B$ to its hereditary hull has the following precise effect.

\begin{theorem}\label{thm:envelope}
For every $B\subseteq G$,
\[
 \dmp^G(B)=\sup_{D\subseteq B}d_{\mathrm{np}}^*(D)
          =\max_{D\subseteq B}d_{\mathrm{np}}^*(D).
\]
In particular, $\dmp^G$ is the least monotone majorant of $d_{\mathrm{np}}^*$, and $\dmp^G(B)>0$ exactly when $B$ contains a strongly non-paradoxical subset in the sense of Bj\"orklund and Fish.
\end{theorem}

\begin{proof}
For $D\subseteq B$ we have $Y_D\subseteq X_B$, which gives the upper bound on $d_{\mathrm{np}}^*(D)$.
To prove attainment, we first show that every $C\in X_B$ belongs to $Y_D$ for some $D\subseteq B$.
The point is to realize the zeros of $C$ as well as its ones.

For finite $F\subseteq C$ write $W(F)=\{h:Fh\subseteq B\}$.
If $W(F_0)$ is finite for some such $F_0$, the sets $W(F\cup F_0)$ have the finite intersection property inside $W(F_0)$.
A common $h$ satisfies $Ch\subseteq B$, so $D=Ch$ gives $R_hD=C$.

Otherwise all $W(F)$ are infinite.
Take increasing finite sets $V_n$ exhausting $G$ and choose $h_n\in W(C\cap V_n)$ so that the windows $V_nh_n$ are pairwise disjoint.
At step $n$ only the finite set $\bigcup_{i<n}V_n^{-1}V_i h_i$ must be avoided.
Now put
\[
 D=\bigcup_{n\ge1}(C\cap V_n)h_n\subseteq B.
\]
Disjointness and right cancellation give $(R_{h_n}D)\cap V_n=C\cap V_n$, so $R_{h_n}D\to C$.

Finally choose an ergodic maximizing law $\mu$ on $X_B$ as in Section~\ref{sec:density-definition}.
Its support contains a point $C$ whose orbit is dense in the support.
Indeed, the orbit saturation of each nonempty relatively open set in the support has full measure by ergodicity, and we can intersect these sets of full measure over a countable base.
Choose $D\subseteq B$ as above for this $C$.
Then $Y_D$ contains the orbit closure of $C$, hence the support of $\mu$.
It follows that $d_{\mathrm{np}}^*(D)\ge\mu(E)=\dmp^G(B)$.
The last assertions follow from monotonicity and the definition of strong non-paradoxicality in \cite{BjorklundFish2015}.
\end{proof}

\subsection{Four examples in the free group}\label{ex:free-group}

Throughout this subsection $F_2=\langle a,b\rangle$, and $|g|$ is reduced word length in these generators.
A finite pattern $F$ fits in $B\subseteq F_2$ if $Fh\subseteq B$ for some $h\in F_2$.
The examples illustrate four different features of $\dmp$.
They also give sets that cannot be obtained from a proper group quotient, as explained at the end of the subsection.

\subsubsection{Finite-products largeness and zero density}\label{ex:null-ip}
A nonempty reduced word $w$ has first and last letters $\alpha(w)$ and $\beta(w)$.
It is cyclically reduced if $\beta(w)\ne\alpha(w)^{-1}$.
Let $\mathcal L=\{a,a^{-1},b,b^{-1}\}$ and \[ \mathcal D=\{(u,v)\in\mathcal L^2:v\ne u^{-1}\}. \]
Thus $\mathcal D$ has twelve elements.
Write $q(w)$ for the vector of counts of the adjacent letter pairs in $w$, with coordinates in $\mathbb Z/2\mathbb Z$ indexed by $\mathcal D$.
Take $q(e)=0$.
Define $B_{\mathrm{IP}}$ to consist of $e$, the nonempty words that are not cyclically reduced, and the cyclically reduced words $w$ for which \[ q(w)_{(\beta(w),\alpha(w))}=1 . \]
Then $B_{\mathrm{IP}}$ is $\IP_{13}^*$ for either order of products, and $\dmp(B_{\mathrm{IP}})=0$.

The finite-products claim is a pigeonhole argument.
For a list of length thirteen, an entry in $B_{\mathrm{IP}}$ already gives a product.
Otherwise all entries are cyclically reduced.
Two have the same ordered pair of endpoints $(u,v)$, since there are only twelve possible endpoint pairs.
Their product in either order is reduced and has endpoints $(u,v)$.
Both words have an even number of $(v,u)$ pairs.
Their junction adds one such pair, so this product belongs to $B_{\mathrm{IP}}$.

We prove the density assertion by tracking patterns translated along the boundary of the tree.
The boundary $\partial F_2$ is the space of infinite reduced words, with the compact topology in which convergence means agreement on successively longer initial segments.
The group acts by left concatenation and cancellation.
Write $h_n\to\xi$ for finite words $h_n$ whose lengths tend to infinity and whose initial segments eventually agree with $\xi$.
For $s\in F_2$, the vector $q(sh_n)-q(h_n)$ then eventually equals a fixed vector $\phi(s,\xi)$.
Indeed, at most $|s|$ letters of $h_n$ are cancelled and every changed pair is determined by $s$ and the first $|s|+1$ letters of $h_n$.
Consequently $\phi(s,\cdot)$ is continuous.
The identity for pair-count differences under multiplication gives the cocycle identity \[ \phi(st,\xi)=\phi(s,t\xi)+\phi(t,\xi). \]
In particular, the formula \[ s(\xi,\ell,\eta)=(s\xi,\ell,\eta+\phi(s,\xi)) \] defines an action on $Z=\partial F_2\times\mathcal L\times(\mathbb Z/2\mathbb Z)^{\mathcal D}$.
Let $A_0\subset Z$ be the clopen set of triples for which the first letter $\alpha$ of $\xi$ satisfies $\alpha=\ell^{-1}$, or $(\ell,\alpha)\in\mathcal D$ and $\eta_{(\ell,\alpha)}=1$.
If $h_n\to\xi$, with last letter $\ell$ and count vector $\eta$ constant, then for each fixed $s\in F_2$ and all large $n$, \begin{equation}\label{eq:ip-boundary-test} sh_n\in B_{\mathrm{IP}}\quad\Longleftrightarrow\quad s(\xi,\ell,\eta)\in A_0 . \end{equation}
In fact the first letter of $sh_n$ agrees with the first letter of $s\xi$, and the last letter of $h_n$ survives the cancellation at the beginning.

Let $\nu$ be an invariant probability on $X_{B_{\mathrm{IP}}}$.
For $C$ in this hull put $W(C)=\{h:Ch\subseteq B_{\mathrm{IP}}\}$.
This is a Borel random subset, since membership of each $h$ is a countable intersection of cylinder conditions.
It satisfies $W(R_t C)=tW(C)$, where $R_t C=Ct^{-1}$.
The event $0<|W(C)|=m<\infty$ has probability zero for each $m$.
Otherwise conditioning on that event would give a translation-invariant random subset of $F_2$ of size $m$.
All its sites would have the same inclusion probability, whose sum over the infinite group cannot equal $m$.
If a finite $F\subseteq C$ has only finitely many witnessing translates, enlarging $F$ inside $C$ gives a family of nonempty sets of witnesses with the finite intersection property inside that finite set.
In this case $W(C)$ is finite and nonempty.
Therefore for $\nu$-almost every $C$, every finite subset has infinitely many witnesses.

For such a $C$ choose witnesses $h_n$ to an increasing finite exhaustion of $C$, with $|h_n|\to\infty$.
Pass to a subsequence so that $h_n\to\xi$ and its last letters and count vectors are constant, say $\ell$ and $\eta$.
By \eqref{eq:ip-boundary-test}, the set \[ L=\{(C,z)\in X_{B_{\mathrm{IP}}}\times Z: sz\in A_0\text{ for all }s\in C\} \] projects onto a $\nu$-conull set.
The set $L$ is closed and invariant under the diagonal action, because $u\in R_t C$ implies $ut\in C$.
There is a probability on $L$ with first marginal $\nu$.
To construct one, approximate $\nu$ by finite atomic probabilities supported on the projection of $L$, lift their atoms to $L$, and take a weak limit.

We next concentrate the boundary coordinate of a lift at a single point while preserving its first marginal $\nu$.
Each nonidentity $g\in F_2$ is conjugate to a nonempty cyclically reduced word $v$.
For $v$, write $v^+$ and $v^-$ for the infinite repetitions of $v$ and $v^{-1}$.
The powers $v^n$ send the complement of any neighbourhood of $v^-$ uniformly towards $v^+$.
Outside such a neighbourhood the amount of cancellation against $v^n$ is bounded, so a prefix of $v^n$ of length tending to infinity survives.
Conjugation gives the same property for $g$, with ends denoted by $g^-$ and $g^+$.
Choose elements with pairwise distinct repelling ends, for example $a^j b a^{-j}$, $j=1,2,\ldots$.
For any boundary probability $\lambda$, the $\lambda$-masses of these repelling points tend to zero.
Choose neighbourhoods with masses tending to zero, and powers that send their complements into neighbourhoods of the attracting points of diameters tending to zero.
Passing to a subsequence of the attracting points, the resulting translates of $\lambda$ converge to a point mass.

Apply this procedure to the boundary marginal of the lift.
Translating the whole lift preserves its first marginal by invariance of $\nu$ and preserves support on $L$.
We obtain a limiting lift with boundary point $\xi$ fixed.
Its finitely many pieces, indexed by $\tau=(\ell,\eta)$, have first marginals $f_\tau\,d\nu$, with $0\le f_\tau\le1$ and $\sum_\tau f_\tau=1$ almost surely.
The next step makes these densities invariant under \[ H=\ker\!\big(F_2\longrightarrow(\mathbb Z/2\mathbb Z)^2\big), \] where the homomorphism records exponent parity in both generators.

For $g\ne e$ and $\xi\ne g^-$, the vector $\phi(g^{2n},\xi)$ is constant for all sufficiently large $n$.
For a cyclically reduced $g=v$, the amount of cancellation against $\xi$ is eventually the length of the common prefix of $\xi$ and $v^-$.
It is finite.
Deleting this fixed suffix from $v^{2n}$ and adjoining the remaining ray changes the count vector by a fixed amount.
The remaining contribution is constant modulo two, by \[ q(v^{2n}) =2n\,q(v)+(2n-1)\,e_{(\beta(v),\alpha(v))}, \] where $e_{(u,v)}$ denotes the coordinate unit vector for the pair $(u,v)$.
For $g=u v u^{-1}$ apply the cocycle identity.
The term involving $u$ is eventually constant because $v^{2n}u^{-1}\xi\to v^+$.

Thus taking Ces\`aro averages of the lift along $g^2,g^4,\ldots,g^{2M}$ and letting $M$ tend to infinity replaces the boundary point by $g^+$ and shifts the finitely many phase labels by one fixed translation of $\eta$.
It replaces each $f_\tau$ by its orthogonal projection $Q_g f_\tau$ onto the $R_{g^2}$-invariant subspace of $L^2(\nu)$.
For this joint limit, test against a continuous function on $X_{B_{\mathrm{IP}}}\times Z$.
Along each phase, its $Z$ argument tends to a fixed limit uniformly for the first coordinate by uniform continuity.
The remaining averages of the densities converge by the mean ergodic theorem.
The new lift again lives on $L$.

The subgroup generated by the squares is $H$.
Every square belongs to $H$, and the quotient by all squares has exponent two, hence is abelian and has at most four elements.
Since $H$ has finite index, it is finitely generated.
For example, one can express its elements by breaking each word into successive steps between its four cosets and using a fixed representative for each coset.
Choose nonidentity $g_1,\ldots,g_m$ whose squares generate $H$, by writing finite generators as products of squares and their inverses.
Choose a separator element $u$ whose two ends differ from all the $g_i^\pm$, using the distinct pairs of ends of the words $a b^j$, $j\ge1$.
We can place the first boundary point away from $g_1^-$ by a principal translate.
Indeed the boundary action is minimal, since one can attach any prescribed prefix to a ray using a single letter at the junction to prevent cancellation.

Now cycle through the Ces\`aro operations for $g_1,u,g_2,u,\ldots,g_m,u$.
Each operation is applicable because the last attracting end differs from the next repelling end.
After the first cycle the boundary point is $u^+$ at the end of every cycle.
Each further cycle therefore adds the same vector modulo two to the phase labels.
Let $\Pi$ denote this permutation, and $Q$ the product of the orthogonal projections in one cycle, acting separately on each density.
Since $\Pi$ and $Q$ commute and $\Pi^2=\id$, the densities after $2j$ further cycles are $Q^{2j} f$, where $f$ denotes the vector of densities after the first cycle.
We now track the successive projections in the powers of $Q$.
The total loss of squared $L^2$-norm is finite, and the loss at any projection equals the squared change due to that projection.
Thus the change at each stage tends to zero.
A cycle endpoint differs in norm by a quantity tending to zero from the preceding stage immediately after any specified projection, since the cycle has fixed length.
Each projected subspace is weakly closed, so any weak $L^2$ cluster point of $Q^{2j}f$ is fixed by every projection.
The limit densities are $H$-invariant and still give a lift on $L$ with first marginal $\nu$, by weak convergence against continuous tests.

Fix a phase $z=(\xi,\ell,\eta)$ of this final lift.
Some $s\in H$ satisfies $sz\notin A_0$.
To verify this, choose a letter $y$ of the generator other than the generator of $\ell$, and a letter $d$ of that same other generator with $d\ne\alpha(\xi)^{-1}$.
Consider \[ s_1=\ell y^2\ell d^2,\qquad s_2=\ell^2 y\ell^{-1}y\ell d^2 . \]
Both words have even exponent parities, begin in $\ell$, and end in $d$.
There is no cancellation against $\xi$.
Their junction contributions agree, and their $(\ell,\ell)$ counts differ modulo two.
Choose the word that makes the new count at $(\ell,\ell)$ zero.
Its new first letter $\ell$ is different from $\ell^{-1}$, so $sz\notin A_0$ as required.
For this phase the measure $f_\tau\,d\nu$ gives zero mass to $\{C:s\in C\}$ by the definition of $L$.
Its invariance under $R_s$ gives zero mass to $E=\{C:e\in C\}$.
Summing over the finitely many phases shows that $\nu(E)=0$.
As $\nu$ was arbitrary, this proves the density assertion.

\subsubsection{Spherical caps traced by rotations}\label{ex:spherical-cap}
Consider the action $\rho:F_2\to SO(3)$ on the unit sphere $S^2\subset\mathbb R^3$ given by \[ \rho(a)=\begin{pmatrix} 1&0&0\\ 0&3/5&-4/5\\ 0&4/5&3/5 \end{pmatrix}, \qquad \rho(b)=\begin{pmatrix} 3/5&-4/5&0\\ 4/5&3/5&0\\ 0&0&1 \end{pmatrix}. \]
The rotations preserve normalized surface area $\sigma$.
For $x_0=(0,0,1)$ and $-1<c<1$ let \[ U_c=\{x\in S^2:\langle x,x_0\rangle>c\}, \qquad B_c=\{g\in F_2:\rho(g)x_0\in U_c\}. \]
Then \begin{equation}\label{ex:cap-density} \dmp(B_c)=\sigma(U_c)=\frac{1-c}{2}. \end{equation}
The acting group $F_2$ is nonamenable.
The action is also nonamenable in the measured sense, since integrating a measurable equivariant field of means on $F_2$ against the invariant probability $\sigma$ would give an invariant mean on $F_2$.

We first verify that $\rho$ is faithful and has dense image.
Use the unit quaternions to represent rotations by conjugation on the imaginary quaternions.
The two matrices above are the rotations corresponding to $(2+i)/\sqrt5$ and $(2+k)/\sqrt5$, with the basis $i,j,k$.
The kernel of this quaternion representation of rotations is $\{1,-1\}$.
To test a nonempty reduced word, write the corresponding unit quaternion with denominator $5^{|w|/2}$.
Its numerator is a product of factors $2\pm i,2\pm k$ in the integral quaternions.
Reduce modulo five and use the matrix representation \[ i\longmapsto\begin{pmatrix}2&0\\0&-2\end{pmatrix},\qquad j\longmapsto\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad k=ij. \]
The defining relations are preserved over $\mathbb F_5$.
The four factor matrices have rank one and distinct image lines.
For each factor, the kernel is the image line of the inverse letter's factor, since the two factors multiply to $5$.
In a reduced word that inverse letter never follows the given factor, so the image line of each factor is not killed by the factor immediately to its left.
Inducting from the right shows that the product has rank one.
The matrix of a scalar has rank zero or two, so the quaternion numerator is not scalar.
Thus $\rho(w)\ne \id$.

The rotation angle $\gamma$ of both generators satisfies $\cos\gamma=3/5$.
If $\gamma/\pi$ were rational, then $2\cos\gamma$ would be an algebraic integer, being the sum of a root of unity and its inverse.
The rational number $6/5$ is not an algebraic integer.
Hence the closure contains all rotations about each of the two axes.
These circles generate $SO(3)$.
Indeed, a rotation about the first axis followed by a rotation about the third sends $x_0$ to any prescribed point.
Every remaining rotation fixing $x_0$ is itself a rotation about the third axis.
This proves density.

For $x\in S^2$ write $C_x=\{g:\rho(g)x\in U_c\}$.
If $F\subseteq C_x$ is finite, then $\bigcap_{g\in F}\rho(g)^{-1}U_c$ is an open neighbourhood of $x$.
By density it contains $\rho(h)x_0$ for some $h$, which gives $Fh\subseteq B_c$.
Thus $C_x\in X_{B_c}$.
The map $x\mapsto C_x$ is measurable and equivariant, since $C_{\rho(t)x}=C_x t^{-1}$.
Its pushforward of $\sigma$ is an invariant probability on $X_{B_c}$ giving $E$ mass $\sigma(U_c)$.

For the upper bound choose a continuous $f\ge\mathbf 1_{U_c}$ with $\int f\,d\sigma<\sigma(U_c)+\varepsilon$, using that the boundary circle is $\sigma$-null.
The average of $f(Rx)$ over Haar probability on $SO(3)$ equals $\int f\,d\sigma$, independently of $x$.
Approximate this Haar average by a finite convex sum of rotations from $\rho(F_2)$, uniformly in $x$.
This is possible by partitioning $SO(3)$ into sets of small diameter, using their Haar masses as weights, and choosing a rotation from $\rho(F_2)$ close to each part.
The function $(R,x)\mapsto f(Rx)$ is uniformly continuous.
Thus, for suitable $g_1,\ldots,g_m\in F_2$ and weights $p_1,\ldots,p_m$, \[ \sum_{i=1}^m p_i f(\rho(g_i)x)<\sigma(U_c)+2\varepsilon \qquad (x\in S^2). \]
In particular, evaluating at $x=\rho(h)x_0$ yields the same upper bound for $\sum_i p_i\mathbf 1_{B_c}(g_i h)$ for every $h$.
If $C\in X_{B_c}$ take $h$ witnessing the pattern $C\cap\{g_1,\ldots,g_m\}$.
The bound then applies to $\sum_i p_i\mathbf 1_C(g_i)$.
Integrating over any invariant law on $X_{B_c}$ gives the upper bound on its intensity, since each $\mathbf 1_C(g_i)$ has the same expectation as $\mathbf 1_C(e)$.
Letting $\varepsilon\downarrow0$ proves equality.
The area formula in \eqref{ex:cap-density} follows by integrating normalized surface area in the height coordinate, whose density is $1/2$ on $[-1,1]$.

\subsubsection{Density and word-metric counting}\label{ex:tree-minima}
Join $g$ to $sg$ for $s\in\mathcal L$.
This gives a four-regular tree on which right translations preserve adjacency.
Assign independent uniform labels $U_g\in[0,1]$ to the vertices.
Let $B_{\mathrm{tree}}$ consist of those vertices whose labels are strictly smaller than the labels of all four neighbours.
For the word ball $V_n=\{g:|g|\le n\}$ and word sphere $\Sigma_n=\{g:|g|=n\}$, almost surely \begin{equation}\label{ex:tree-density} \dmp(B_{\mathrm{tree}})=\frac12,\qquad \lim_{n\to\infty}\frac{|B_{\mathrm{tree}}\cap V_n|}{|V_n|} =\lim_{n\to\infty}\frac{|B_{\mathrm{tree}}\cap\Sigma_n|}{|\Sigma_n|} =\frac15 . \end{equation}

Each vertex is selected with probability $1/5$, since among its own label and the four neighbour labels each is equally likely to be the unique minimum.
Selection indicators for vertices at distance greater than two depend on disjoint labels and are independent.
A radius-two ball has $1+4+12=17$ vertices.
Thus for a finite nonempty set $W$ of vertices, $\operatorname{Var}(|B_{\mathrm{tree}}\cap W|/|W|)\le 17/|W|$.
The sizes of both $V_n$ and $\Sigma_n$ grow exponentially.
Chebyshev's inequality and Borel--Cantelli give the two limits.

Adjacent vertices cannot both be strict local minima.
Thus $X_{B_{\mathrm{tree}}}$ consists of independent sets, meaning sets with no two adjacent vertices.
To see that almost surely the hull contains \emph{every} independent set, fix a finite independent set $F$.
Requiring labels below $1/3$ on $F$ and above $2/3$ on all its neighbours gives $F\subseteq B_{\mathrm{tree}}$ with positive probability.
Translates of this finite window into pairwise disjoint sets give infinitely many independent trials with the same probability.
Such translates can be chosen inductively, excluding the finitely many right multipliers that cause a collision with an earlier window.
Thus some right translate of $F$ occurs almost surely.
There are countably many finite $F$, so the hull almost surely contains all independent sets.

In any invariant law on this hull, the events $e\in C$ and $a\in C$ are disjoint and have the same probability.
The intensity is at most $1/2$.
The two parity classes of word length form independent sets, and each right translation permutes them, since parity is a homomorphism.
The equally weighted probability on the two classes is invariant and attains $1/2$.
The density records the independent patterns that occur somewhere in the tree, while the word-ball counts record the frequency of local minima in this particular configuration.

\subsubsection{Full measure-preserving density and zero lower WAP content}
\label{ex:wap-annuli}
Let $M_n=n(n+1)/2$ for $n\ge0$.
Form a set of words by retaining alternating intervals of lengths: \[ B_{\mathrm{ann}}=\{g\in F_2: M_{2j}\le |g|<M_{2j+1} \text{ for some }j\ge0\}. \]
Both $B_{\mathrm{ann}}$ and its complement are right thick.
Here this means that every finite $F\subseteq F_2$ has some right translate $Fh$ in the set.
Indeed, put $R=\max_{f\in F}|f|$ for $F\ne\varnothing$.
The word-metric triangle inequality gives $\big||fh|-|h|\big|\le R$.
Choose $|h|$ in the middle of a retained or discarded interval of width greater than $2R+1$, according to which set is wanted.
For a right-thick set the hull contains the full configuration $F_2$, whose point mass is invariant and gives intensity one.
Hence \[ \dmp(B_{\mathrm{ann}}) =\dmp(F_2\setminus B_{\mathrm{ann}})=1. \]
Proposition~\ref{prop:wap-bounds} now gives upper WAP content one for $F_2\setminus B_{\mathrm{ann}}$.
Because $f\mapsto 1-f$ sends WAP minorants of $\mathbf 1_{B_{\mathrm{ann}}}$ to WAP majorants of $\mathbf 1_{F_2\setminus B_{\mathrm{ann}}}$, the lower WAP content of $B_{\mathrm{ann}}$ is zero.

\subsubsection{Cosets of normal subgroups}\label{ex:normal-cosets}
All four examples avoid containing a whole coset of a nontrivial normal subgroup of $F_2$.
This shows that none of these examples are obtained by first constructing a set of positive $\dmp^G$ density in some countable group $G$, and then pulling it back to $F_2$ via a surjective homomorphism $\pi:F_2\rightarrow G$ with nontrivial kernel.
The mechanisms differ, and it is worth checking the claim for each example.

\paragraph{The finite-products example.}
Fix $w\in F_2$ and a nontrivial $N\trianglelefteq F_2$.
By conjugating a nonidentity element of $N$, choose a nonempty cyclically reduced $n\in N$.
Choose $\ell\in\mathcal L$ different from the first and last letters of $w$, with arbitrary $\ell$ if $w=e$.
There is a reduced two-letter word $p=\gamma\delta$ whose first letter $\gamma$ uses the other generator than $\ell$, and for which both $pn$ and $np^{-1}$ are reduced concatenations.
For the second letter $\delta$, exclude $\gamma^{-1}$, $\alpha(n)^{-1}$, and $\beta(n)$.
At least one letter remains.
Put $t_j=\ell^j p$ for $j=1,2$, and $r=\ell^{-1}p$.
The words \[ v_j=(t_j n t_j^{-1})\,w\,(r n r^{-1}) \] are reduced throughout and lie in $wN$ by normality.
They both begin and end with $\ell$, so they are cyclically reduced.
Increasing $j$ from one to two creates one $(\ell,\ell)$ pair in the beginning of $t_j$, and one $(\ell^{-1},\ell^{-1})$ pair in the inverse segment.
All other pair counts are unchanged.
The two $(\ell,\ell)$ counts have opposite parities, so one of the words lies outside $B_{\mathrm{IP}}$.

\paragraph{The spherical caps.}
The closure $K_N=\overline{\rho(N)}$ is a nontrivial closed normal subgroup of $SO(3)$ because $\rho$ is faithful and has dense image.
Every nontrivial closed normal subgroup of $SO(3)$ is all of $SO(3)$.
For a direct proof, take a nonidentity rotation in such a subgroup.
Conjugate it by small rotations that move its axis, and multiply each conjugate by the inverse of the original.
The subgroup then contains nonidentity rotations with angles tending to zero.
By conjugating each to the same oriented axis and taking powers, one can approximate every rotation about that axis.
As the subgroup is closed and normal, it contains all rotations.
It follows that $\rho(wN)x_0$ is dense in $S^2$.
In particular it meets the open region $\{x:\langle x,x_0\rangle<c\}$ outside $U_c$.
Thus $wN$ is not contained in $B_c$.

\paragraph{Local minima on the tree.}
For each $w\in F_2$ and nonidentity $n\in F_2$, the ray of points $wn^m$, $m\ge1$, consists of distinct vertices.
One can select infinitely many of them at pairwise distance greater than two, because each radius-two neighbourhood is finite.
Their selection indicators are independent with probability $1/5$ of being one, so the whole ray is contained in $B_{\mathrm{tree}}$ with probability zero.
There are only countably many pairs $(w,n)$, and a single realization can be chosen with this property and \eqref{ex:tree-density}.
Every coset $wN$ with $N\ne\{e\}$ contains one such ray.

\paragraph{Alternating annuli.}
For $w\in F_2$ and $n\ne e$, write $n=u v u^{-1}$ with $v$ nonempty and cyclically reduced.
Since $|v^m|=m|v|$, the triangle inequality gives \[ \big|\,|wn^m|-m|v|\,\big|\le |wu|+|u^{-1}|. \]
The removed intervals have arbitrarily large widths and lie arbitrarily far from zero.
Choose a removed interval with enough room for a positive multiple $m|v|$ at distance more than $|wu|+|u^{-1}|$ from both endpoints.
Then $wn^m$ has length in that interval, so lies outside $B_{\mathrm{ann}}$.
For a coset $wN$ we can take $n\in N\setminus\{e\}$.

If $\pi:F_2\to H$ is a group homomorphism with nontrivial kernel, every nonempty pullback $\pi^{-1}(D)$ contains a coset of $\ker\pi$.
Thus none of the four examples contains such a pullback.
In particular this applies to surjective homomorphisms with nontrivial kernel and $\dmp^H(D)>0$, since surjectivity makes the pullback nonempty.
The kernel condition matters.
For example, embed $F_2$ in $F_2\times\Z$ by $g\mapsto(g,0)$.
Any $B\subseteq F_2$ is the pullback of $(B\times\{0\})\cup(F_2\times\{1,2,\ldots\})$, a right-thick set of measure-preserving density one.
Thus the coset obstruction rules out a source in a proper quotient of $F_2$.

\section{Uniform finite-products recurrence}\label{sec:finite}

\subsection{From idempotents to a uniform rank}\label{sec:rank}

For one action a direct argument gives a uniform rank and illustrates the finite-products condition.
Given $g_1,\ldots,g_r$, put $Q_0=e$ and $Q_i=g_1\cdots g_i$.
For $i<j$, \[ \mu(T_{Q_i}A\cap T_{Q_j}A) =c_A(Q_i^{-1}Q_j) =c_A(g_{i+1}\cdots g_j). \]
The sum of the measures of all pairwise intersections, with both orders and the diagonal included, is $\int(\sum_{i=0}^r\one_{T_{Q_i}A})^2\,d\mu\ge(r+1)^2\mu(A)^2$ by Cauchy--Schwarz.
The diagonal contributes $(r+1)\mu(A)$.
If $r+1\ge2/\delta$ and $\mu(A)\ge\delta$, some off-diagonal intersection has measure greater than $\delta^2/2$.
This produces a consecutive product, which is one of the allowed increasing products.
For several actions we obtain a rank by combining an infinite recurrence statement with compactness.

Write $\beta G$ for the compact space of ultrafilters on the discrete group $G$.
For $D\subseteq G$, its closure $\overline D$ in $\beta G$ consists of the ultrafilters containing $D$.
For a bounded real function $f$, its $p$-limit is the unique value $a$ for which $\{g:|f(g)-a|<\eta\}$ belongs to $p$ for every $\eta>0$.
We use the multiplication on $\beta G$ given by \[ (pq)\text{-}\lim_g f(g) =p\text{-}\lim_s q\text{-}\lim_t f(st) \] for bounded scalar functions $f$ on $G$.
In this convention $\beta G$ is a compact right-topological semigroup.

\begin{proposition}[Recurrence along idempotents]\label{prop:idempotent}
Under the hypotheses of Theorem~\ref{thm:main}, if $\mu(A)>0$ and $p\in\beta G$ satisfies $p^2=p$, then \[ p\text{-}\lim_g c_A(g)>0. \]
\end{proposition}

Section~\ref{sec:idempotent-proof} proves Proposition~\ref{prop:idempotent}.

\begin{proof}[Proof of the $\IP_r^*$ assertion of Theorem~\ref{thm:main}]
For a sequence $(g_n)$ in $G$, the intersection of the closures of the finite-products tails $\FP(g_n:n\ge m)$ in $\beta G$ is a nonempty compact subsemigroup.
Indeed, suppose $p,q$ lie in the intersection and fix a tail.
For each product $s$ in that tail, choose one expression for $s$ and let $j$ be its last index.
The products from indices after $j$ can be appended on the right of $s$, and they form a set in $q$.
Therefore for each $s$ in a set belonging to $p$, the set of $t$ with $st$ in the specified tail belongs to $q$.
The tail thus belongs to $pq$.
By the compact semigroup idempotent lemma, proved in Section~\ref{sec:maps}, the intersection contains an idempotent.
Proposition~\ref{prop:idempotent} thus gives a positive return on $\FP(g_n:n\ge1)$.

Let $\Gamma$ be the free group on $s_1,s_2,\ldots$, and put $Y=\{0,1\}^{\Gamma^k}$.
Use the shift action $(\sigma_a y)(h)=y(ha)$ for $a,h\in\Gamma^k$.
The action in coordinate $i$ is the restriction along the $i$-th coordinate embedding, so the coordinate actions cross-commute.
Write $A_0$ for the identity cylinder.
The $\Gamma^k$-invariant Borel probabilities $\nu$ on $Y$ satisfying $\nu(A_0)\ge\delta$ form a compact space.
For each nonempty increasing word $w$ in the generators let $c^\nu_{A_0}(w)$ denote the cumulative return correlation in this system.
It is continuous in $\nu$ because it is the measure of a clopen cylinder.
The open sets $c^\nu_{A_0}(w)>0$ cover the space by the first paragraph applied to $(s_n)$.
A finite subcover uses only $s_1,\ldots,s_r$, for some $r$.
The maximum of its finitely many correlations has a positive minimum.
Choose $\varepsilon$ strictly between zero and that minimum.

For an arbitrary list $g_1,\ldots,g_r$ in $G$, send $s_i$ to $g_i$ for $i\le r$ and the other generators to the identity.
Pull the joint $G^k$-action back through the induced homomorphism $\Gamma^k\to G^k$, and take the binary name law of $A$.
This law belongs to the compact space above, and the return correlations along words agree with those along their images.
One of the words in the subcover gives the desired product.

For the opposite order, abbreviate the original action tuple by $T$ and the reversed tuple by $T^{\mathrm{rev}}$.
The change of variables $x=P_k(g)y$ in the correlation at $g^{-1}$ gives \[ c_A^{T}(g^{-1})=c_A^{T^{\mathrm{rev}}}(g). \]
Indeed $P_j(g^{-1})P_k(g)=T_{j+1}(g)\cdots T_k(g)$.
Inversion sends the increasing products of $g_1^{-1},\ldots,g_r^{-1}$ to the decreasing products of $g_1,\ldots,g_r$.
Apply the increasing result to the reversed tuple and the list of inverses.
\end{proof}

\subsection{A mixed density and finite-products property}\label{sec:mixed}

Given $N\subseteq G$ and a nonempty finite $F\subseteq G$, write
\[
 D_N(F)=\{g\in G:Fg\subseteq N\}=\bigcap_{a\in F}a^{-1}N.
\]
Thus $D_N(F)$ is the set of base points for right translates of $F$ inside $N$.
In particular, $D_N(F)\subseteq N$ if $e\in F$, and $e\in D_N(F)$ if and only if $F\subseteq N$.

\begin{definition}[Mixed density and $\IP_r^*$ property]\label{def:mixed}
Let $r,s,q\in\N$ with $s\le r$, and let $0<\gamma\le1$.
A set $N\subseteq G$ has the \emph{mixed $\dmp$--$\IP_r^*$ property of order $s$ with bounds $(q,\gamma)$} if, for every list $g_1,\ldots,g_r\in G$, there are nonempty sets of indices
\[
 I_1<\cdots<I_s\subseteq\{1,\ldots,r\},
 \qquad I<J\ \text{meaning}\ \max I<\min J,
\]
such that, on putting $h_i=\prod_{j\in I_i}^{\longrightarrow}g_j$ and $F=\{e\}\cup\FP(h_1,\ldots,h_s)$, we have
\[
 F\subseteq N,\qquad
 D_N(F)\ \text{is }\IP_q^*,\qquad
 \dmp^G(D_N(F))\ge\gamma.
\]
Products within and between blocks are taken in increasing index order.
\end{definition}

Already for $s=1$ we find a product $h$ of the prescribed list in $N$ for which $N\cap h^{-1}N$ has both a uniform finite-products rank and a positive density bound.
For general $s$ the same base point must work for every product of the selected blocks.
The property passes to supersets and implies that $N$ is $\IP_r^*$ and $\dmp^G(N)\ge\gamma$.
In fact $F\subseteq N$ also follows by testing $D_N(F)$ on the all-identity list.

\begin{theorem}[Mixed $\IP_r^*$-Szemer\'edi theorem]\label{thm:mixed}
For every $k\ge1$ and $0<\delta\le1$ there are $r\in\N$ and $\varepsilon,\eta>0$ depending only on $k,\delta$ with the following property.
Let $T_1,\ldots,T_k$ be cross-commuting probability-preserving left actions of a countably infinite group $G$ and let $\mu(A)\ge\delta$.
Then
\[
 N=\left\{g\in G:\mu\!\left(\bigcap_{j=0}^k P_j(g)^{-1}A\right)>\varepsilon\right\}
 \quad\text{is }\IP_r^*,\qquad \dmp^G(N)\ge\eta.
\]
Moreover, for every $s\ge1$ there are integers $r_s\ge s$, $q_s\ge1$ and a number $\gamma_s>0$, depending only on $k,\delta,s$, such that this same $N$ has the mixed $\dmp$--$\IP_{r_s}^*$ property of order $s$ with bounds $(q_s,\gamma_s)$.
The threshold $\varepsilon$ is independent of $s$.
All assertions hold also for decreasing products, with the same constants.
\end{theorem}

The direct images in the abstract give the same conclusions.
Indeed, the reversal identity in Section~\ref{sec:rank} gives
$\mu(\bigcap_{j=0}^k P_j(g)A)=c_A^{T^{\mathrm{rev}}}(g)$, so we can apply Theorem~\ref{thm:mixed} to the reversed tuple at the same parameter $g$.

\begin{example}\label{ex:mixed-strict}
Even an $\IP_2^*$ set of density one can fail the mixed property for $s=1$ at every finite rank.
Let $H$ and each $K_a$, $a\in H\setminus\{0\}$, be vector spaces of countably infinite dimension over $\mathbb F_2$ and use additive notation for
\[
 G=H\oplus\bigoplus_{0\ne a\in H}K_a,\qquad
 C=\bigcup_{0\ne a\in H}\bigl(a+(K_a\setminus\{0\})\bigr),\qquad N=G\setminus C.
\]
The sum of two elements of $C$ either has zero $H$-component or has nonzero components in two distinct $K_a$'s.
In either case the sum belongs to $N$, proving that $N$ is $\IP_2^*$.
Any finite set can be translated into $N$ by adding a vector with nonzero components in two summands $K_a$ unused by that set.
Thus $\dmp^G(N)=1$ by right thickness.

Now take an arbitrarily long linearly independent list in $H$.
Every nonempty sum $a$ from the list is nonzero, and $N\cap(N-a)$ misses $K_a\setminus\{0\}$.
The latter contains all nonempty sums from an infinite linearly independent sequence.
Hence none of these intersections is even $\IP^*$.
\end{example}

\subsection{An invariant law for the translates of a correlation}\label{sec:corr-law}

The example in Section~\ref{ex:null-ip} prevents us from deducing positive density from a finite-products rank alone.
For a multiple correlation we will construct an invariant probability on the orbit closure of the function itself.
We start with a mean that is stationary under a random walk on $G$.

Fix a probability weight $\lambda$ with $\lambda(h)>0$ for every $h\in G$.
There is a mean $m$ on the bounded real functions on $G$ such that
\begin{equation}\label{eq:walk}
 m_g f(g)=\sum_{h\in G}\lambda(h)m_g f(hg).
\end{equation}
Indeed, take a weak-$*$ cluster point of $n^{-1}\sum_{i=0}^{n-1}\lambda^{*i}$, where $\lambda^{*0}$ is the point mass at $e$.
Left convolution by $\lambda$ changes these averages in norm by at most $2/n$ and is weak-$*$ continuous on means, since the series defining $g\mapsto\sum_h\lambda(h)f(hg)$ converges uniformly.

\begin{lemma}\label{lem:walk-invariance}
Let $T_1,\ldots,T_k$ be as in Theorem~\ref{thm:mixed}.
For bounded measurable real functions $f_0,\ldots,f_k$ on $X$, put
\[
 c(g)=\int_X f_0(x)\prod_{j=1}^k f_j(P_j(g)x)\,d\mu(x).
\]
Every mean satisfying \eqref{eq:walk} obeys $m_g c(ag)=m_g c(g)$ for every $a\in G$.
\end{lemma}

\begin{proof}
We induct on $k$, the case $k=0$ being constant.
Put $u(g)=\prod_{j=1}^k f_j\circ P_j(g)$ in the real Hilbert space $L^2(\mu)$.
For $a,b\in G$ consider the positive semidefinite kernel
\[
 K(a,b)=m_g\langle u(ag),u(bg)\rangle.
\]
For each fixed $a,b$ write $b_j=(f_j\circ P_j(a))(f_j\circ P_j(b))$.
Changing variables by $y=T_1(g)x$ and using cross-commutation gives
\[
 \langle u(ag),u(bg)\rangle
 =\int_X b_1(y)\prod_{j=2}^k b_j\bigl(T_2(g)\cdots T_j(g)y\bigr)\,d\mu(y).
\]
This is a correlation with $k-1$ moving terms.
Applying the induction hypothesis to its left translate by $h$ gives
\[
 K(ah,bh)=K(a,b)\qquad(a,b,h\in G).
\]

Let $\mathcal H$ be the Hilbert space spanned by vectors $w_a$ with $\langle w_a,w_b\rangle=K(a,b)$, obtained by quotienting the formal span by null vectors and completing.
Thus $U_hw_a=w_{ah}$ extends to a surjective isometry, with inverse $U_{h^{-1}}$.
There is a vector $z\in\mathcal H$ with
\[
 \langle z,w_a\rangle=m_g c(ag).
\]
Indeed, for every finite family of real scalars $t_a$, Cauchy--Schwarz gives
\[
 \left|\sum_a t_a m_g c(ag)\right|^2
 \le \|f_0\|_2^2\,m_g\left\|\sum_a t_a u(ag)\right\|_2^2
 =\|f_0\|_2^2\left\|\sum_a t_a w_a\right\|_{\mathcal H}^2.
\]
Applying \eqref{eq:walk} to $g\mapsto c(ag)$ now gives $z=\sum_h\lambda(h)U_h^*z$ by testing against every $w_a$.
Consequently
\[
 \sum_h\lambda(h)\|U_h^*z-z\|^2
 =2\|z\|^2-2\left\langle\sum_h\lambda(h)U_h^*z,z\right\rangle=0.
\]
Every weight is positive, so each $U_h^*$ fixes $z$.
Pairing with $w_e$ proves the claim.
\end{proof}

\begin{proposition}[Density of common translates]\label{prop:translate-density}
For the actions and event of Theorem~\ref{thm:mixed} write $N_t=\{g:c_A(g)>t\}$.
If $F\subseteq G$ is nonempty and finite, $0\le b<t$ and $D_{N_t}(F)$ is $\IP_q^*$, then
\[
 \dmp^G\bigl(D_{N_b}(F)\bigr)\ge 2^{1-q}.
\]
\end{proposition}

\begin{proof}
Define $y_g(a)=c_A(ag)$ and let $Y$ be the closure of $\{y_g:g\in G\}$ in $[0,1]^G$.
The shifts $(R_h y)(a)=y(ah)$ satisfy $R_hy_g=y_{hg}$.
By the Riesz representation theorem there is a probability $\nu$ on $Y$ given by
\[
 \int_Y \varphi\,d\nu=m_g\varphi(y_g)\qquad(\varphi\in C(Y;\mathbb R)).
\]
This probability is invariant.
Indeed, for a coordinate monomial $\varphi(y)=\prod_{i=1}^\ell y(a_i)$, the function $\varphi(y_g)$ is a single correlation of the form in Lemma~\ref{lem:walk-invariance} on $(X^\ell,\mu^{\otimes\ell})$.
Use the diagonal actions and the input at vertex $j$ given by
\[
 (x_1,\ldots,x_\ell)\longmapsto
 \prod_{i=1}^\ell\one_A(P_j(a_i)x_i),\qquad 0\le j\le k.
\]
The lemma gives invariance for each monomial, and Stone--Weierstrass gives it for all continuous functions.

Write $D=D_{N_t}(F)$.
There exists $L\subseteq G$ with $|L|\le 2^{q-1}$ and $G=\bigcup_{a\in L}a^{-1}D$.
To see this, take a longest list whose nonempty increasing products all miss $D$, allowing the empty list.
Its length is at most $q-1$.
Let $L$ consist of its products together with $e$.
Appending any $g\in G$ produces a product $ag\in D$ for some $a\in L$.

Consider the closed set $V=\{y\in Y:y(f)\ge t\text{ for all }f\in F\}$.
The finite union $\bigcup_{a\in L}R_a^{-1}V$ contains every $y_g$, hence all of $Y$.
Invariance gives $\nu(V)\ge1/|L|$.
For $y\in Y$ put
\[
 C_y=\{h\in G:R_hy\in V\}.
\]
If $H\subseteq C_y$ is finite, then $y(fh)\ge t$ for all $f\in F$, $h\in H$.
Since $b<t$, we may choose $g$ with $c_A(fhg)>b$ simultaneously for these finitely many pairs.
Thus $Hg\subseteq D_{N_b}(F)$ and $C_y\in X_{D_{N_b}(F)}$.
The name map $y\mapsto C_y$ is Borel and intertwines the shifts.
Its image law has identity marginal $\nu(V)$, proving the bound.
\end{proof}

\subsection{Choosing the blocks and their common translates}\label{sec:blocks}

We use the following finite form of Hindman's unions theorem \cite{Hindman1974}.
The order of the blocks matters because the group need not be abelian.

\begin{lemma}[Finite unions]\label{lem:finite-unions}
For $m,\ell\ge1$ there is $U(m,\ell)\in\N$ such that every $m$-colouring of the nonempty subsets of $\{1,\ldots,U(m,\ell)\}$ admits $\ell$ nonempty blocks $I_1<\cdots<I_\ell$ all of whose nonempty unions have the same colour.
\end{lemma}

\begin{proof}
Identify each nonempty finite subset of $\N$ with the corresponding increasing word in the free generators $s_i$ used in the proof of Theorem~\ref{thm:main}.
Take an idempotent $p$ containing every finite-products tail of $(s_i)$, as constructed there.
In a colouring of all these words some colour class $C$ belongs to $p$.
Put $C'=\{x\in C:x^{-1}C\in p\}$.
Then $C'\in p$ by $p^2=p$, and $x^{-1}C'\in p$ for every $x\in C'$.
Indeed, apply idempotence to $x^{-1}C\in p$ and use $y^{-1}(x^{-1}C)=(xy)^{-1}C$.

Having chosen ordered blocks with all their products in $C'$, choose the next word in $C'$, in the tail beyond the last block, and in $x^{-1}C'$ for every previous nonempty product $x$.
These are finitely many members of $p$, so the construction continues.
Concatenating the words gives exactly the unions of the blocks.
If no finite bound existed, a diagonal subsequence of colourings of arbitrarily long initial segments avoiding $\ell$ such blocks would give an infinite colouring avoiding them as well.
\end{proof}

In particular, the intersection of at most $m$ sets that are each $\IP_u^*$ is $\IP_{U(m,u)}^*$.
Otherwise, for a list of length $U(m,u)$ whose products miss the intersection, colour each nonempty index set by the first of the sets missed by its product.
The resulting $u$ blocks give a list all of whose products miss that one set, a contradiction.

\begin{proof}[Proof of Theorem~\ref{thm:mixed}]
Apply the already established $\IP_r^*$ assertion of Theorem~\ref{thm:main} at measure $\delta$ to obtain a rank $r$ and a threshold $0<\alpha<\delta$, decreasing the threshold if necessary.
Apply the same assertion at measure $\alpha$ to obtain a rank $u$ and a threshold $0<t<\alpha$.
Set
\[
 \varepsilon=t/2,\qquad \eta=2^{1-r},\qquad H=N_\alpha,\qquad N=N_\varepsilon.
\]
Then $H$ is $\IP_r^*$, $e\in H$, and $H\subseteq N$.
Proposition~\ref{prop:translate-density} with $F=\{e\}$ and thresholds $\varepsilon<\alpha$ gives $\dmp^G(N)\ge\eta$.

We claim that \emph{every} nonempty finite $F\subseteq H$ has many common translates in $N$, with bounds depending only on $k,\delta$ and an upper bound $m$ for $|F|$.
For each $a\in F$ put
\[
 A_a=\bigcap_{j=0}^k P_j(a)^{-1}A,\qquad \mu(A_a)=c_A(a)>\alpha.
\]
For every $g\in G$ we have
\[
 \bigcap_{j=0}^k P_j(g)^{-1}A_a
 \ \subseteq\ \bigcap_{j=0}^k P_j(g)^{-1}P_j(a)^{-1}A
 =\bigcap_{j=0}^k P_j(ag)^{-1}A.
\]
Thus $c_{A_a}(g)\le c_A(ag)$, and the second application
of the $\IP_r^*$ assertion of Theorem~\ref{thm:main}
shows that $a^{-1}N_t$ is $\IP_u^*$.
By Lemma~\ref{lem:finite-unions} and its consequence, $D_{N_t}(F)$ is $\IP_q^*$ for $q=U(m,u)$.
Since $D_{N_t}(F)\subseteq D_N(F)$, Proposition~\ref{prop:translate-density} yields
\[
 D_N(F)\ \text{is }\IP_q^*,\qquad \dmp^G(D_N(F))\ge 2^{1-q}.
\]
The separate events $A_a$ all have measure greater than the same $\alpha$.
This is what allows us to keep $\varepsilon$ fixed as $|F|$ increases.

Now fix $s\ge1$ and take
\[
 r_s=U(2,\max\{r,s\}),\qquad q_s=U(2^s,u),\qquad \gamma_s=2^{1-q_s}.
\]
Given a list of length $r_s$, colour each nonempty index set according to whether its product belongs to $H$.
The monochromatic blocks given by Lemma~\ref{lem:finite-unions} must have every nonempty product in $H$, since there are at least $r$ blocks and $H$ is $\IP_r^*$.
Take the first $s$ block products $h_1,\ldots,h_s$.
Then $F=\{e\}\cup\FP(h_1,\ldots,h_s)\subseteq H$ and $|F|\le 2^s$, so the claim proves the mixed property.
Reversing the original list and renumbering the selected blocks in reverse order gives the decreasing version, with the same left translates $a^{-1}N$.
\end{proof}
Theorem~\ref{thm:mixed} also completes the proof of the
positive-density assertion of Theorem~\ref{thm:main},
after decreasing $\varepsilon$ if necessary.

\begin{corollary}[Common translates of corner parameters]\label{cor:mixed-patterns}
With the notation of Section~\ref{sec:applications}, suppose that $\dmp^S(B)\ge\delta>0$.
For the constants of Theorem~\ref{thm:mixed}, both $N_\varepsilon(B,\theta)$ and $N_0(B,\theta)$ have the mixed property of every order $s$ with ranks $r_s,q_s$ and density bound $\gamma_s$.
In particular, for the corners of Corollary~\ref{cor:CountableGroupSzemeredi}, the blocks may be chosen so that
\[
 \left\{g\in G:\dmp^{G^k}(B_{ag})>\varepsilon
             \text{ for every }a\in\{e\}\cup\FP(h_1,\ldots,h_s)\right\}
\]
is $\IP_{q_s}^*$ and has $\dmp^G$-density at least $\gamma_s$.
\end{corollary}

\begin{proof}
By \eqref{eq:pattern-domination}, the threshold return set in Theorem~\ref{thm:mixed} is contained in $N_\varepsilon(B,\theta)$.
The same inclusion holds for the sets of common base points of any fixed $F$.
Apply the theorem and specialize to $\theta=\id_{G^k}$ for the last assertion.
\end{proof}

\section{Proof of recurrence along idempotents}\label{sec:idempotent-proof}

We prove Proposition~\ref{prop:idempotent} in this section.
For each $g$, the correlation $c_A(g)$ is the probability that all coordinates of the random tuple \[ (x,P_1(g)x,\ldots,P_k(g)x),\qquad x\sim\mu, \] belong to $A$.
We study the limiting law along $p$.
Initially the copies of $x$ coincide.
The limiting law can be far from this diagonal law, so the task is to retain enough information about the diagonal to force a positive probability of $A^{k+1}$.

We work on a standard Borel probability space.
Indeed the binary name of $A$ under the countable joint action of $G^k$ takes values in the compact metrizable space $\{0,1\}^{G^k}$, and every return correlation is the probability of a finite cylinder there.
We use measurable versions and identify maps and functions modulo null sets.
We repeatedly disintegrate probabilities on standard Borel spaces.
A probability kernel $K(x,\cdot)$ can be realized as a measurable function of $x$ and an independent uniform variable.
For a kernel on $[0,1]$ this is the inverse distribution function construction.
A Borel coding of a standard Borel space into $[0,1]$ reduces the general case to it.

The proof proceeds by adding one physical coordinate at a time, starting with the last action.
At an intermediate stage let $J$ index the coordinates already present.
Row $i$ is a measurable function of the variables on the face $J\setminus\{i\}$ and its subfaces.
We construct two laws on the same face variables.
\begin{enumerate}
\item The \emph{reference law} is generated by drawing variables in increasing order of face size, using independent randomness at each face conditional on its lower faces.
Its physical rows will have the desired $p$-limit distribution.
\item The \emph{witness law} has the same marginal on every entire proper face, and its physical rows all equal one point of law $\mu$.
\end{enumerate}
The next subsection proves that, under these two conditions, a positive witness probability of simultaneous face events implies a positive reference probability.
One can see the need for this assertion already with two rows.
Take a constant common base and two independent uniforms as the row variables of the reference law.
The witness may use the same uniform in both rows, with the same individual row laws.
The diagonal has reference probability zero.
Yet if two local events both hold for the common witness value on a set of positive measure, both hold with positive probability for the independent pair.
The support lemma extends this reasoning to the dependent faces of a simplex.

The induction also maintains face maps whose $p$-limits realize the prescribed motions.
Section~\ref{sec:maps} uses these maps to find an idempotent projection onto a stationary factor.
Section~\ref{sec:grid} replicates the variables in a grid and identifies conditional moments of the stationary labels that this projection preserves.
Sections~\ref{sec:array}--\ref{sec:lift} use those identities to sample an output grid with the same stationary labels and construct local maps for the individual faces.
Section~\ref{sec:induction} joins a new physical row to this grid and implements its motion.
A final identity row keeps the original point $x$, giving the full tuple in the display above.

\subsection{Hierarchies and support}\label{sec:hier}

Let $J$ be a finite nonempty set of parts.
A \emph{cell} has one variable $Z_I$ at each $I\subsetneq J$, including $\varnothing$.
Write \[ Z[I]=(Z_K)_{K\subseteq I},\qquad Z[<I]=(Z_K)_{K\subsetneq I}. \]
We call $Z[I]$ the entire face of type $I$.
A \emph{hierarchy} is the reference law $\rho$ given by sampling each $Z_I$ from a kernel of $Z[<I]$, with independent randomness at each node.
A kernel may be a point mass.
More generally we use the same rule on a finite downward closed family of nodes.
A witness $\omega$ is any law on the cell with the reference marginal on every entire proper face.
It may be singular relative to $\rho$.
We also call a variable or collection \emph{proper} when it has its specified reference marginal.
Even when the two laws coincide we distinguish their roles.

A \emph{grid} has a set of indices in each part.
A node of type $I$ specifies one index in each part of $I$.
Its parents are all restrictions to strict subsets.
In the reference grid use the same kernel at every node of a given type, with independent seeds.
The empty node is shared.
A cell of the grid uses one index in every part.
Its variables are the nodes obtained by restriction to proper subsets.
When the index $0$ is distinguished in each part, we can instead start with the witness at the all-zero cell, and sample all nodes involving other indices by the reference kernels.
Every other cell has the reference law, since the nodes it shares with the origin form one entire proper face.
The same definitions apply to countable grids.
For instance, for three parts a grid contains an empty node, a singleton variable at each index in each part, and a pair variable at each choice of indices in two parts.
Conditional on the singleton variables and the common empty node, all the pair variables are independent.
Two distinct cells may share a singleton or a pair, so their joint laws need this information in addition to their individual cell marginals.

\begin{lemma}[Transfer of support]\label{lem:support}
On a finite hierarchy let each of finitely many observations be measurable on a downward closed set of nodes.
Let another law have the same marginal as the reference law on each of these sets.
Any intersection of individual observation events of positive probability under the other law has positive reference probability.
If the observations take values in separable metric spaces, every closed relation between their values holding almost surely under the reference law holds almost surely under the other law.
\end{lemma}
\begin{proof}
Use independent uniform seeds for the samplers.
Lift the other law to seeds by drawing, independently given the variables, each seed from its posterior given that node and its parents.
On every downward closed set in the statement this is exactly the reference disintegration.
This follows by factoring the joint law of seeds and nodes in sampling order.
Thus the seed marginal on each indicated set is product measure.

For an intersection of $m$ events use refining finite partitions of the individual seed spaces generating their Borel fields.
For almost every point of the intersection under the lifted law, the conditional reference density of each event on its local partition cell tends to one by martingale convergence and the prescribed marginal.
Choose one common level and a point where all densities exceed $1-1/(2m)$, with all cells of positive mass.
Conditioning reference measure on the full product box leaves these local densities unchanged by independence.
The union bound proves positivity.
The complement of a closed relation is a countable union of open rectangles, which proves the last assertion.
\end{proof}

We often use this for equalities of integrals.
A bounded function of a local observation and additional independent seeds can be regarded as an $L^1$-valued function of the observation, taking sections in the seeds.
This is measurable by bounded simple approximation.
We may put all sections on a common probability space by ignoring unused seeds.
If $|f_i|,|g_i|\le1$, \begin{equation}\label{eq:L1} \left|\int\prod_i f_i-\int\prod_i g_i\right| \le\sum_i\|f_i-g_i\|_1 . \end{equation}
The product integral thus gives a continuous function on the indicated closed unit-bounded subsets of separable $L^1$.
In applying the lemma, the section functions will be fixed before taking a singular coupling.

\subsection{Idempotents acting on faces}\label{sec:maps}

Suppose the rows are $X$-valued maps $\xi_i=\xi_i(Z[J\setminus\{i\}])$, $i\in J$, of law $\mu$.
Prescribe measure-preserving left actions $R_i$ of $G$ on $X$ for their motions.
Fix $p^2=p$ in $\beta G$.
Form the discrete semigroup $M$ of all tuples \[ s=(g_s,(S_s^I)_{I\subsetneq J}) \] where $S_s^I$ is a measure-preserving map on the entire face with its reference law.
Use composition $S_{st}^I=S_s^I S_t^I$ and $g_{st}=g_sg_t$.
Maps may be taken modulo face null sets.
For ultrafilters use \[ (qr)\text{-}\lim_s b(s) =q\text{-}\lim_s r\text{-}\lim_t b(st). \]
This gives the usual compact right-topological semigroup $\beta M$.
We use the elementary fact that every nonempty compact right-topological semigroup contains an idempotent.
Indeed choose a minimal nonempty compact subsemigroup $C$ by the chain intersection property.
For $a\in C$, $Ca=C$ by minimality.
Then $\{b\in C:ba=a\}$ is a nonempty compact subsemigroup, so contains $a$.

\begin{definition}\label{def:admiss}
An ultrafilter $q$ on $M$ is \emph{admissible} for the given data if the following hold.
\begin{enumerate}
\item Its projection to $G$ is $p$.
\item For $K\subset I\subsetneq J$, the two copies of the output on $K$, obtained by restricting $S_s^I Z[I]$ or using $S_s^K Z[K]$, agree in the limit along $q$.
Agreement means that the $L^2$ distance of any fixed bounded measurable test on the two copies tends to zero under the reference face marginal.
\item On each of the two input laws $\rho,\omega$, the output list of entire faces has limiting law the list from $\rho$, tested against products of fixed bounded measurable tests on the individual entire faces.
\item Each output row $\xi_i(S_s^{J\setminus\{i\}}Z[J\setminus\{i\}])$ agrees in the same $L^2$ sense with $R_i(g_s)\xi_i$.
\end{enumerate}
\end{definition}

Conditions 2 and 3 concern different aspects of the limit.
Condition 2 says that a shared face has a single output in the limit.
Condition 3 says that the assembled outputs have the reference law, including when the input has the witness law.
The compatibility requirement is tested in $L^2$ so we can enforce it with finite partitions, which will be useful in Section~\ref{sub:implement}.

\paragraph{Graph convention.}
We retain the input and the list of outputs jointly in the ultrafilter limit.
This gives a probability law by coding each standard variable in a countable binary sequence and taking finite-dimensional cylinder limits.
Each individual variable has a fixed marginal, so its code is in the required Borel image almost surely.
Bounded measurable tests on such a variable are available by approximation.
The entire input can be retained as one variable of fixed law.
At the limit the list of outputs is consistent and is a proper cell $Z'$.
Tests measurable only on that joint law are evaluated there by approximation, never by choosing arbitrary versions on inconsistent lists at finite times.
On a replicated grid retain every node output from its own entire face.
The same convention works when only each individual output cell is known to have law $\rho$.

\begin{lemma}[Choice of stationary factor]\label{lem:min}
The admissible class is a closed subsemigroup of $\beta M$.
If nonempty it contains an idempotent $q$ whose reference graph operator is conditional expectation onto a factor $\cD$ contained in the ranges of the reference graph projections of all admissible idempotents.

Suppose a countable exterior group acts on each entire face by compatible measure-preserving automorphisms, preserves both cell laws and acts equivariantly on the rows by an action on $X$ commuting with every $R_i$.
Then $\cD$ is invariant as a factor under this group.
\end{lemma}
\begin{proof}
The defining conditions are closed because they specify scalar ultralimits.
In a product of two admissible ultrafilters first hold the outer tuple $s$ fixed.
For compatibility, compare the intermediate copies with the fixed test composed with the smaller-face outer map.
The resulting discrepancy tends to zero.
The remaining error is the compatibility error for $s$, since the inner larger-face map preserves its law.
The physical comparison works in exactly this order, with the fixed test composed with $R_i(g_s)$.
For the output law, each fixed outer product test is still a product of tests on intermediate entire faces.
The inner limit puts these faces in the reference law for either input, and the outer limit does so again.
The time projection is $p^2=p$.

For admissible $r$ let $K_r$ denote conditional expectation of a reference output test given the reference input, and $V_r$ the corresponding operator from $L^2(\rho)$ to $L^2(\omega)$ with witness input.
Both are contractions.
The map $r\mapsto K_r$ is weak operator continuous, first for products of face tests and then by contraction and density.
The same two-step computation gives \begin{equation}\label{eq:compose} K_{qr}=K_r K_q,\qquad V_{qr}=V_r K_q . \end{equation}
Indeed at each fixed outer tuple the inner limit acts on the outer product test.
Move the inner operator onto the input weight by its adjoint, leaving a fixed $L^2(\rho)$ weight for the outer limit.

A contractive idempotent on a Hilbert space is an orthogonal projection.
Its range here consists of the functions equal at the two ends of the graph, by the identity for the second moment of their difference.
This space is $L^2$ of a factor, by applying bounded Borel functions to equal variables.
Any orthogonal projection in the compact operator image lifts to an idempotent since its inverse image is a nonempty closed subsemigroup.
For two such projections $P,Q$, the powers of $PQP$ converge strongly to the projection onto $\ran P\cap\ran Q$, by spectral calculus for a positive contraction.
This projection belongs to the image by compactness.
The decreasing net of projections for all finite intersections converges strongly to the projection onto the full intersection, again in the image.
Conjugation of every face map by an exterior element preserves admissibility and permutes the family of projection ranges.
The smallest range is therefore invariant.
\end{proof}

Choose this idempotent and let $D$ be a standard label generating $\cD$.
We call it the full stationary label for $q$.
For the countable exterior group we may include all translates of a countable generating family in the label, so the action on it is represented by coordinate permutations.
Equation~\eqref{eq:compose} gives $V_q=V_qK_q$.

\subsection{Conditional moments on replicated grids}\label{sec:grid}

The factor $\cD$ consists of the variables that can be read with the same value at the input and the output.
We would like to recover this label even when the input has the witness law.
To do so, we sample new cells around the witness cell.
All the new cells have the reference law, so their labels agree with their output labels.
The following argument compares their joint distributions conditional on the origin.
The example below explains why an argument based on preservation of the whole replicated law would be too strong.

The maps on an entire face preserve its marginal.
They can send two independent draws over common parents to outputs which, in the limit, share extra information.
For instance, take two parts, a sequence of independent fair bits at the empty node, an independent fair bit at the first singleton and a constant at the other.
Write the variable at the empty node as $u=(u_1,u_2,\ldots)$.
At time $n\ge1$ delete the first $n$ entries on all copies of the sequence, and set the singleton bit equal to $u_n$.
These maps form a semigroup, preserve the single-cell law and agree exactly on shared faces.
Yet all replicas of the singleton bit have identical output.
We first identify tests for which the conditional law is transported correctly.

\begin{lemma}[Backward recovery and conditional expectation]\label{lem:backward}
Let $q$ be an idempotent on a discrete semigroup acting by probability-preserving maps $S_s$ on a standard probability space, with $S_{st}=S_s\circ S_t$.
Write $f_s=f\circ S_s$ and $Q=\mathbb E[\,\cdot\mid\mathcal R]$ for a factor $\mathcal R$.
Suppose $\ql_s\|(1-Q)c_s\|_2=0$ for every bounded base function $c\in L^\infty(\mathcal R)$.
Say $f\in L^2$ is recoverable if for every $\varepsilon>0$ some finite list of fixed bounded functions $e_i$ and uniformly bounded $c_{i,s}\in L^\infty(\mathcal R)$ gives \[ \ql_s\Big\|f-\sum_i c_{i,s}(e_i)_s\Big\|_2<\varepsilon. \]
Both the bound and the list may depend on $\varepsilon$.
The recoverable functions form $L^2(\mathcal C)$ for a factor $\mathcal C\supseteq\mathcal R$.
Every one satisfies \[ \ql_s\big\|Qf_s-(Qf)_s\big\|_2=0. \]
\end{lemma}

\begin{proof}
Recoverability defines a closed linear space containing the base and closed under conjugation.
Its bounded members form an algebra.
Indeed approximate the first factor with error controlled against the bound of the second, then the second with error controlled against the uniform bound of the first approximants.
Products of approximants have the required form.
Continuous clipping of any real recoverable to a fixed bounded interval preserves recoverability by the Lipschitz estimate and polynomial approximation on the bounded range of each chosen approximant.
Level indicators thus follow by bounded convergence.
This gives the factor claim.

All limits below use $q$.
Define the continuous seminorm $L(f)=\lim_s\|Q f_s-(Qf)_s\|_2$.
The base hypothesis extends to square-integrable base functions by truncation.
Thus in the cross term the second argument can be replaced by its $Q$-projection with vanishing error.
We may then drop $Q$ on the first argument, giving \[ L(f)^2=\lim_s\|Q f_s\|_2^2-\|Q f\|_2^2. \]
For fixed bounded $e$, idempotence implies \[ \lim_s L(e_s)^2 =\lim_s\lim_t\|Q e_{st}\|_2^2-\lim_s\|Q e_s\|_2^2=0 . \]
For bounded $a$ and bounded base $c$, replacing $c_t$ by $Q c_t$ gives $L(ca)\le\|c\|_\infty L(a)$.
Apply this at each fixed $s$ to $c_{i,s}(e_i)_s$, then pass to the outer limit in $s$.
Continuity and the defining approximation prove $L(f)=0$.
\end{proof}

Apply this lemma to the maps of type $I$ with base the entire strict parent tuple $Z[<I]$.
Its hypothesis holds by compatibility.
Indeed first approximate a parent test in its true marginal by a sum of products on individual smaller faces.
When evaluated using the entire $I$ map the error is unchanged.
Each factor can then use its own face map, and the result depends on the old parents.
We write $C_I$ for a standard Borel label of the recoverable factor including the parents, coded by countably many coordinates.

Fix the admissible idempotent $q$ from now on.
For a finite grid consider a product of bounded tests, one on the stationary label $D$ of each cell, all of modulus at most one.
A set of individual nodes $U$ is upper if every node containing a member of $U$ belongs to $U$.
Define $H_U$ by integrating this product over fresh independent kernel samplers at the nodes in $U$, with the remaining nodes held fixed.
This is a function of the remaining variables.

\begin{lemma}[Conditional moments]\label{lem:moments}
On the graph of the reference grid, with inputs $Z$ and outputs $Z'$, \begin{equation}\label{eq:moment} H_U(Z)=H_U(Z') \quad\text{a.s.} \end{equation}
The same conclusion holds for a grid started from the witness at the origin, provided that the origin test is constant and every member of $U$ contains at least one nonzero index.
\end{lemma}

\begin{proof}
\emph{Evaluation and approximation.}
At the output of a reference grid, each cell is proper by admissibility, even if several cells together have a singular joint law.
Realize the fresh variables in $U$ using independent uniforms.
Each cell test, as a section in these seeds, depends only on the remaining nodes of its own cell.
This gives a well-defined $L^1$-valued observation at that restricted cell marginal.
By \eqref{eq:L1}, approximating each section by bounded simple sections costs at most the sum of the individual integrated errors.
We may take the sections constant on finite rectangular partitions of the remaining nodes of that cell by standard product approximation in its marginal.
On multiplying and integrating we get finite sums of products of fixed tests of individual remaining nodes, approximating $H_U$ in $L^2$ since we may keep the approximants bounded by one.
These estimates work for every coupling with the given restricted cell marginals.
This also explains the meaning of $H_U(Z')$.
For the witness input we only use nonorigin cells in evaluating the product.

\emph{The sections in a maximal remaining node.}
We prove \eqref{eq:moment} first for reference input by induction from $U=\varnothing$, for which it is cellwise stationarity.
Suppose the identity holds for $U$.
Fix a maximal remaining node of type $I$.
Denote its variable by $r$, its parents by $a$, and the other remaining variables by $w$.
Conditional on $a$, $r$ and $w$ are independent by maximality.
Write $\nu_a$ for the conditional law of $w$.
In the graph, $(a',r')$ is given by the map $S_s^I$ in fixed tests.
When testing the other remaining outputs $(a',w')$, use each node's own entire-face map, in particular the smaller-face maps for the parents.
Thus these tests use only $(a,w)$ and time.
The parent projection of $S_s^I(a,r)$ could use $r$ at finite times.
Compatibility identifies the two versions on fixed tests in the graph.

For bounded $b$ consider \[ f(a,r)=\int H_U(a,r,w)b(a,w)\,d\nu_a(w). \]
This is recoverable over $a$.
Indeed, in \eqref{eq:moment} approximate the output side to any prescribed $L^2$ accuracy by a sum of products of fixed tests as above.
Group its terms into tests $e_i(a',r')$ times products of tests of the other outputs.
In the limit the same bound holds for the distance from the fixed input $H_U$ to the corresponding finite sum at actual times.
This follows by expanding the square in the graph convention.
In that sum the other outputs use only $(a,w)$ and time.
Multiply by $b$ and integrate over $w$ at fixed $(a,r)$.
The result has the form $\sum_i c_{i,s}(a)e_i(S_s^I(a,r))$ with the required bounded coefficients and with error at most $\|b\|_\infty$ times the preceding error.
The section therefore belongs to the factor $C_I$.
It follows that, in the reference law, \begin{equation}\label{eq:C} H_U(a,r,w)\text{ is measurable in }(C_I(a,r),a,w). \end{equation}
For example, subtract the conditional expectation on the indicated variables.
To make this explicit, let $H=H_U(a,r,w)$, write $C=C_I(a,r)$, and put $\widehat H=\E[H\mid C,a,w]$.
Since the conditional law of $w$ given $(a,r)$ depends only on $a$, \[ \E[\widehat H b\mid a,r]=\E[\widehat H b\mid C,a] =\E[H b\mid C,a]=\E[H b\mid a,r], \] where the last step uses recoverability of the section.
Thus every section against $b(a,w)$ of the difference vanishes by conditional independence and the section assertion.
Test against products with functions of $(a,r)$ to conclude.

\emph{Redrawing under a possibly singular output law.}
In the reference law duplicate $r$ by an independent draw $r^*$ over $C_I(a,r)$.
By \eqref{eq:C} the two values of $H_U$ agree.
At the graph output also redraw $r'^*$ by the reference conditional kernel over $C_I(a',r')$, independently of everything else given this label.
We claim \begin{equation}\label{eq:redraw} H_U(a',r',w')=H_U(a',r'^*,w') . \end{equation}
In the remaining hierarchy replace the maximal node by the single pair $(r,r^*)$.
Each restricted output cell, with this pair included whenever applicable, has the correct marginal.
Indeed before the redraw it had that marginal for its single variable, and the kernel for the redraw uses only the entire face in that cell.
Each restricted cell is downward closed.
Use Lemma~\ref{lem:support} for its list of sections in the independent seeds for $U$, recording both sections if applicable.
Equality of the two product integrals is a closed relation by \eqref{eq:L1}.
This proves \eqref{eq:redraw}, without any joint absolute continuity assumption.

\emph{Eliminating the node.}
Condition on $\cL=\sigma(a,w,a',w')$ in the joint graph.
The conditional law of $r$ is the reference kernel over $a$, since the other output nodes can be tested without using $r$ at finite times.
Also, given $\cL$, the law of $C_I(a',r')$ is its reference law over $a'$.
To see this, take any bounded test $e$ of the recoverable factor.
Against products of bounded tests of the other old and new nodes, first integrate $e\circ S_s^I$ over $r$ given $a$ at finite times.
By Lemma~\ref{lem:backward} this conditional mean may be replaced with vanishing error by $(\E[e\mid a])\circ S_s^I$, which reads the fixed conditional mean at $a'$ in the graph.
This proves the assertion by density.
Consequently $r'^*$ given $\cL$ has the fresh reference kernel over $a'$.
Taking conditional expectations in \eqref{eq:moment} with \eqref{eq:redraw} now gives the desired identity with this node adjoined to $U$.
Any upper set can be built in this order.

\emph{Witness input.}
Start again at the empty set, using only nonorigin cell tests.
These are stationary since their inputs have the reference law.
At an elimination step the node being eliminated has a nonzero index.
Hence its conditional law given the other remaining variables is still the reference kernel over its parents.
The assertions \eqref{eq:C} and \eqref{eq:redraw} use the already proved reference result and the restricted output marginals.
The argument conditional on $\cL$ uses only freshness of the eliminated node given the other input variables and its proper face law.
In particular it permits conditioning also on the input and output at the origin.
This proves the witness assertion.
\end{proof}

\begin{proposition}[Entrance at the witness]\label{prop:trace}
Let $W$ have the witness law and $V$ be its single-cell graph output.
There is a measurable $d(W)$ with $D(V)=d(W)$ almost surely, and \begin{equation}\label{eq:entrance} \law(V\mid W)=\rho(\,\cdot\mid D=d(W)). \end{equation}
In the exterior setting of Lemma~\ref{lem:min} the trace $d$ is equivariant.
If one attaches infinitely many extra indices to $W$ and records the old $D$-labels off the origin, the conditional law of this punctured label array given $W$ is its reference law given origin label $d(W)$.
\end{proposition}
\begin{proof}
In a finite subgrid integrate all nodes involving any nonzero index.
In Lemma~\ref{lem:moments}, $H_U$ for a product of nonorigin tests becomes a function of the origin cell alone.
On the reference graph this function is fixed, so it is measurable in the full $D$.
On the witness graph the same conditional moment at $W$ equals the one at $V$.
The auxiliary old seeds are independent of $V$ given $W$, by testing at finite times against fixed origin output tests.
Thus the conditional law of the other old labels given $W,V$ is the one obtained by attaching reference auxiliaries to $V$.
All finite products give this identity on the countable grid.
In particular, inserting $D(V)$ at the origin gives a label array of exactly its reference distribution.

In the reference array the origin label is determined by the others.
Here is a proof.
Quantize the label into $l$ symbols.
Approximate this symbol from finite partitions of its independent input seeds with error at most $\eps<1/2$.
On a grid of side $n$ there are only $O(n^{|J|-1})$ such seeds, because the top face is absent.
The Shannon entropy of the symbol array on this grid is bounded above by \[ O_\eps(n^{|J|-1})+n^{|J|}\big(h(\eps)+\eps\log l\big), \] where $h$ is binary entropy.
This follows by recording the quantized seeds, then for each symbol an error bit and the correction when necessary.
The chain rule and separate exchangeability bound the same entropy below by $n^{|J|}$ times the conditional entropy of the origin symbol given all other symbols in the infinite array.
Let $n$ go to infinity and then $\eps$ to zero.
Apply the conclusion to countably many generating quantizations.

Hence $D(V)$ is determined by the old punctured labels, which are functions of $W$ and the auxiliary seeds.
Conditional independence of $V$ and these seeds given $W$ forces $D(V)=d(W)$.
The first paragraph now gives the stated punctured law, since its conditional moments at $V$ are $D$-measurable.
Further, $V_q f=V_q K_q f$ gives \eqref{eq:entrance} by evaluating the conditional mean at $d(W)$.

For equivariance, the exterior transformations transport the hierarchy kernels, by disintegration on each entire face.
Thus they act diagonally on the reference and witness grids, and send the nonorigin labels to their transforms.
The almost sure recovery function of the punctured labels is equivariant under the reference label distribution by uniqueness of the origin value.
The punctured distribution is the same at the witness.
Applying this recovery on the transformed witness grid yields equivariance of $d$.
Countability permits one common conull set.
\end{proof}

\subsection{Local sampling in an exchangeable array}\label{sec:array}

An array is separately exchangeable if its law is unchanged by separate finite permutations of the indices in each part.
Observations may be indexed by any subsets of the parts, with one index for each part of the subset.
Thus a node of a grid, and a test on a whole cell, are both allowed as observations.
All arrays here are countable.
We give the precise sampling facts we need, including their short proofs.

\subsubsection{An auxiliary set of indices}

In each part take a countably infinite set $B$ of auxiliary indices and infinitely many additional indices.
For a tuple of additional indices on a subset $I$, record all observations on the subgrid allowing only indices from $B$ and these specified indices in their respective parts.
Call this the subgrid field at that node.
It includes the subgrid fields at its parents and can be coded by a standard random variable.
For one distinguished choice of additional indices write these fields as $\cF_I$.

\begin{lemma}[Subgrid fields]\label{lem:reservoir}
For a separately exchangeable array the subgrid fields on all additional indices have a replicated hierarchy law, with the top type allowed.
In particular a field is relatively independent of the fields at all nodes not containing that node, over its strict parent fields.
\end{lemma}
\begin{proof}
At a specified node take a bounded test $f$ centered over the join of its strict parent fields.
Test it against a product of bounded finite observations in the noncontaining fields.
Approximate $f$ in $L^1$ by a finite test $f_0$ in its field.
By permutations fixing the indices used by $f_0$ and the specified additional indices, move all other additional indices of the product to unused members of $B$, avoiding also the finitely many members of $B$ occurring in the product.
The moved product is measurable on the strict parent fields, since each factor misses at least one of the specified indices.
Exchangeability and two approximations by $f_0$ prove zero correlation with $f$.
For the empty node the independence assertion is vacuous.
By density this proves the asserted relative independence.
Disintegrating in increasing order on finite collections closed under parents gives the hierarchy, with the same kernels at like types by exchangeability.
\end{proof}

\begin{lemma}[Local sampling]\label{lem:local}
Suppose $P$ is an array on a downward closed family of types with a replicated hierarchy law.
Let other observations be jointly separately exchangeable with it.
Use a distinguished index $0$ in each part.
Let $\cQ_I$ be the joint subgrid fields using these zeros and an auxiliary infinite set as in Lemma~\ref{lem:reservoir}.
Write $P[I]$ for the distinguished node of type $I$ together with its parents, using no auxiliary indices.
For nonempty $I$ in the family, \begin{equation}\label{eq:local} P[I]\ \ind\ \bigvee_{K\subsetneq I}\cQ_K \ \bigm|\ P[<I]. \end{equation}
Consequently one can first sample the entire distinguished $P$-diagram, then generate the indicated $\cQ_I$'s using one fresh independent uniform per node and kernels depending only on $P[I]$ and the strict lower $\cQ_K$'s.
Here one retains just the joint fields indexed by the given downward closed family.
\end{lemma}
\begin{proof}
Let $a$ be a test of the $P$-node and its parents, bounded by one and centered by its own hierarchy kernel.
Test $a(\bzero)$ against a product of finite tests of modulus at most one from the lower joint fields.
For every part of $I$ replace zero by an average over $N$ unused additional indices.
By exchangeability the expectation does not change.
The average for each realization has the form \[ \mathbb E_{\mathbf j}\,a(\mathbf j) \prod_{i\in I} b_i(\mathbf j_{I\setminus\{i\}}), \qquad |b_i|\le1. \]
Indeed each other test misses one of these indices.
Repeated Cauchy--Schwarz, each time averaging first in the coordinate omitted by the factor being removed, bounds the $2^{|I|}$-th power of its absolute value by \[ \mathbb E_{\mathbf j^0,\mathbf j^1} \prod_{\alpha\in\{0,1\}^I} \mathcal C^{|\alpha|}a((j_i^{\alpha_i})_{i\in I}), \] where $\mathcal C$ is conjugation and the averages use independent uniform choices.
For choices having two different indices in each part, the expectation of the product is zero by the independent centered innovations of the $P$-hierarchy given the lower nodes.
The remaining choices have proportion at most $|I|/N$.
Letting $N$ increase, then using density, gives \eqref{eq:local}.

By Lemma~\ref{lem:reservoir} we may generate the $\cQ_I$'s in order of size from their lower fields.
In each kernel first sample $P[I]$ over its parents, using \eqref{eq:local}, and then disintegrate the rest of $\cQ_I$ over that observation and the lower joint fields.
At the empty node use ordinary disintegration.
The product of these kernels can be ordered with all the $P$-innovations first since they use only their own parents.
This proves the last assertion.
\end{proof}

\subsubsection{An application to stationary labels}\label{sub:split}

On a reference grid with distinguished indices $0$ and auxiliary indices $B$, for $I\subseteq J$ write $F_I$ for the entire old subgrid with zeros allowed only in $I$, and $H_I$ for the analogous subarray of cell labels $D$.
We use the same symbols for their fields.
Thus $H_I\subseteq F_I$.
For all $I\subseteq J$, \begin{equation}\label{eq:Hlower} H_I\ \ind\ \bigvee_{K\subsetneq I} F_K \ \bigm|\ \bigvee_{K\subsetneq I} H_K . \end{equation}
Here is the detail about the two uses of auxiliary indices.
Extend the grid by infinitely many new choices for each distinguished index.
Treat $B$ as fixed.
By Lemma~\ref{lem:reservoir} applied to the original exchangeable label array, the $H$-fields form a replicated hierarchy on these new choices, including $0$.
The $F$-fields do also.
Apply Lemma~\ref{lem:local} with $P=H$, together with $F$, on this new array, using a further infinite supply among the new choices for its auxiliary indices.
This gives \eqref{eq:Hlower}, since the joint lower fields there include the distinguished $F_K$.
The empty case is trivial.

In particular the proper joint law can be sampled in order of increasing $|I|$, first the new information of $H_I$ over its own strict parents and then the rest of $F_I$ over $H_I$ and the old strict parents.
To check this, the $F_I$ have the hierarchy law, $H_I$ is a function of $F_I$, and \eqref{eq:Hlower} factors each corresponding kernel.
There is no old node with zero support all of $J$.
Thus the $F_I$ for strict $I$ contain every old variable.
In particular, taking $I=J$ in \eqref{eq:Hlower} gives a second proof of recovery at the origin, independent of the entropy calculation.
Indeed $H_J$ is measurable in $\bigvee_{K\subsetneq J} F_K$, so \eqref{eq:Hlower} forces it to be measurable in $\bigvee_{K\subsetneq J}H_K$, which consists exactly of the punctured labels.
The sampling order for the strict types and this recovery at the top will permit us to add one part.

\subsection{Enlarging the list of face observations}\label{sec:enlarge}

A family of functions of local variables, varying with time, need not by itself have a hierarchical limiting array law.
We now retain enough information on the smaller faces to ensure such a law.
This is a countable construction.

\begin{lemma}[Enlargement]\label{lem:enlarge}
On a proper hierarchy and its replicated grid prescribe at each type $I$ countably many bounded real functions of $Z[I]$, varying with $s$, each uniformly bounded in $s$.
Use the same functions at each copy of that type.
There are countable binary lists $L_{I,s}(Z[I])$ encoding these observations and the lists at all parents, for which the joint cylinder limit along $q$ on the reference grid is a replicated hierarchy $L$.
One can include fixed standard labels and moving standard labels of fixed law.
On a single witness cell each limiting entire $L$-face has its reference marginal.
\end{lemma}
\begin{proof}
Use bits of successively accurate dyadic approximations for bounded functions and countable separating binary codes for standard variables.
For the latter the fixed distribution gives almost sure decoding in the limit.
Include the parent lists at each containing node, using the same formulas.
For $I\ne\varnothing$ put \[ \|u\|_{\Box,I}= \sup_{|b_i|\le1} \left|\E\,u(Z[I])\prod_{i\in I} b_i(Z[I\setminus\{i\}])\right| \] in the reference face marginal, with real measurable tests.
In a round, for each cylinder indicator $f_s$ from the current list at $I$, each partition $\cP_s$ by finitely many current parent bits, and each positive integer $m$, choose functions $b_{i,s}$ within $1/m$ of the supremum for $f_s-\E[f_s\mid\cP_s]$.
Add their codes to the corresponding smaller faces and carry all added codes up to containing faces.
Perform countably many rounds and take the union.
Every finite prescription from the final lists occurred together at some round.

Take the limiting law of all the binary lists on the countable grid by finite cylinder probabilities.
For a fixed final cylinder $f_s$ at one node, exhaust the strict parent bits by increasing finite partitions $\cP_{n,s}$.
Write $f_{n,s}=\E[f_s\mid\cP_{n,s}]$, and in the limit write $f,f_n,f_*$ for the cylinder and its conditional expectations on the $n$-th partition and on all strict parent bits, respectively.
For each fixed $n$ the finite table $f_n$ evaluated on the parent bits differs from $f_{n,s}$ by $o_q(1)$ in $L^1$, by the probability ratios on positive limiting atoms and negligible mass of the other atoms.
The added witnesses for $n,m$ therefore give \[ \ql_s\|f_s-f_{n,s}\|_{\Box,I} \le \left|\E\,(f-f_n)\prod_{i\in I} b_i\right|+1/m \le \|f_*-f_n\|_1+1/m \] since the limiting $b_i$'s are strict parent tests.
Let $m$ and then $n$ tend to infinity.

To see that this gives the grid law, test the cylinder against a product of bounded cylinder tests at nodes none of which contains the given node.
At actual times first sample the given entire face, then generate all outside variables by their independent seeds.
Freeze the outside seeds.
Every other test uses the given face only through its intersection with its own node, a strict subface.
This follows recursively from the parent rule, with indices required to agree in an intersection.
Group the tests by a missing index.
For real tests bounded by one the absolute correlation with $f_s-f_{n,s}$ is bounded by the displayed supremum.
Taking the limits proves that the cylinder has conditional mean $f_*$ given all these noncontaining nodes including the parents.
Density and sampling in increasing size give the required replicated hierarchy, with a single common empty node.
Finally each witness entire face has the reference law at every time, giving the last assertion.
\end{proof}

\subsection{Lifting a motion to a grid}\label{sec:lift}

This is the step that enables iteration.
A positive index will mean an auxiliary index in $B$.
The \emph{zero support} of a node is the set of parts in which that node uses index $0$.
A node of zero support $I$ belongs to $F_I$.
The fields $F_I,H_I$ are as in Section~\ref{sub:split}.

Let $O$ denote an old input grid with one distinguished index in each part and the auxiliary indices $B$.
Its origin has either law $\rho$ or law $\omega$.
In both cases all other nodes use fresh reference kernels.
At the origin retain the face marks of Lemma~\ref{lem:enlarge} including the old variables and the outputs of the $S_s^I$, in the graph limit.
Denote the complete distinguished list by $L^0$, its old cell by $O^0$, and its output cell by $V^0$.
Thus $V^0$ always has law $\rho$.
Write $K_v$ in this section for the kernel adding the $B$-nodes by fresh reference sampling over a cell or array $v$.
We use the symbol $K_q$ only for the graph operator of Section~\ref{sec:maps}.

\begin{proposition}[A local realization]\label{prop:lift}
There is a sampling rule for an output grid $W$ with the following properties under either input law.
\begin{enumerate}
\item $W^0=V^0$.
Conditional on $L^0$, the remaining nodes of $W$ have law $K_{V^0}$.
\item At every nonorigin cell the label computed in $W$ equals the old one in $O$.
At the origin the output label is the old one on reference input, and the trace $d(O^0)$ on witness input.
\item For a node of zero support $I$, the output uses only the entire distinguished face $L^0[I]$, the old subgrid $F_I$, and independent additional uniforms at subsets of $I$.
The same fixed functions work for both input laws.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{Step 1. A coupling with infinitely many distinguished copies.}
Use reference input for this step.
Give each part two countably infinite families of indices $A_0$ and $B$, where $0\in A_0$.
The $A_0$ indices are copies of the distinguished index.
Use subscripts $A$ for the subgrid with all indices in $A_0$ and $B$ for the collection of nodes with at least one $B$-index.
Retain on the former grid the enlarged limiting lists $L$, including $O_A,V_A$.
Here $V_A$ is the limiting output on those nodes.
Its individual cells have the reference law.
The arrays are separately exchangeable within the two index families.

Given $L$, the old $B$-nodes have law $K_{O_A}$.
Let $L_s$ denote the marks at a finite time.
For a cylinder test $a$ of the marks and fixed bounded tests $b,h$, one has \[ \E[a(L_s)h(O_A)b(O_B)] =\E[a(L_s)h(O_A)K_{O_A}b]. \]
Indeed the marks at each finite time use just the old $A_0$-grid.
Both sides pass to the graph limit by approximation of their fixed old weights under the unchanged old grid law.
By Lemma~\ref{lem:moments}, for every finite product of label tests the moment under $K_{O_A}$ equals that under $K_{V_A}$, retaining the respective given nodes.
Take $U$ to consist of precisely the nodes with at least one $B$-index in the finite grid being tested.
Thus given $L$ the full old label array has exactly the law of the labels generated over $V_A$ by $K_{V_A}$.
A countable determining family suffices here.

Set $W_A=V_A$.
Draw $W_B$ by disintegrating $K_{V_A}$ given the label array it generates, using the realized old label array.
This posterior is defined almost surely by the equality of laws just proved.
The full arrays of labels agree and \begin{equation}\label{eq:posterior} \law(W_B\mid L)=K_{V_A}. \end{equation}
This equation averages over the old $B$-nodes.
The joint law remains separately exchangeable, by invariance of the construction and uniqueness of conditional probabilities under the countable group of finite permutations.
Restricting to index $0$ and $B$ in each part yields the reference output grid, and the conditional law in assertion 1 follows since each fresh sampler only uses its own parents.

\emph{Step 2. Obtaining local sampling functions.}
Now regard the $A_0$ indices as the indices of an array in their own right.
At a node of type $I$ record $L_I$ and all old nodes whose $A_0$-index tuple is precisely the specified tuple on $I$, with arbitrary $B$-indices elsewhere.
Denote this array by $P$.
The $P$-array has a replicated hierarchy law.
Indeed $L$ has this law by Lemma~\ref{lem:enlarge}, and conditional on $L$ all additional old nodes are fresh over $O_A$.
For each $A_0$-support, one can sample its old $B$-nodes in order of total size, using only the current $L$-face and already drawn nodes at that support or smaller supports.
The independent seeds for distinct nodes are disjoint.
Equivalently, one can interleave these kernels with those generating $L$, since the old nodes added at a support use no higher $L$ data.
The empty support includes all old nodes using only $B$.

Take $W$ as the other jointly exchangeable observations in Lemma~\ref{lem:local}, using infinitely many spare $A_0$-indices as the auxiliary set of that lemma.
The distinguished $P$-diagram uses just $0,B$ and contains $L^0$ and the old grid $O$ there.
The residual joint fields are sampled by local kernels over this diagram.
Every required $W$-node has strict zero support, so one can omit any residual kernel at the full type.
Composing the samplers gives the fixed functions in assertion 3.
In particular the spare $A_0$-indices are integrated into the kernels.
The functions on the witness use the distinguished list only at its origin.

\emph{Step 3. Passing to the witness.}
Now use the limiting distinguished list $L^0$ on witness input.
Its entire proper faces have the same laws as before.
Given $L^0$, generate the old $B$-nodes over $O^0$ by the reference kernels and use the independent residual sampler uniforms of Step 2.
This gives the intended input distribution, since at each actual time the distinguished marks use no auxiliary indices.
Each single proper support has its reference law.
Thus every nonorigin cell has its required label agreement, since all its variables use just the support of its zero indices and subsets thereof.
Likewise $W_I^0=V_I^0$ transfers separately at each strict type $I$, since the equality uses only that support and its seeds.
The origin label is now prescribed by Proposition~\ref{prop:trace}.

We still need the \emph{joint} output distribution.
For any finite product $f$ of fixed tests of individual nodes in the $0,B$ grid the reference identity from \eqref{eq:posterior} reads \begin{equation}\label{eq:fresh} \E[f(W)\mid L^0]=\int f(V^0,w)\,K_{V^0}(dw). \end{equation}
The left side is the integral of a product of fixed functions over independent seeds for the old $B$-nodes and the residual samplers.
By Step 2 each factor involves only an entire proper face of $L^0$ and those seeds.
On the right the same statement holds using fresh seeds for the output, since $V^0[I]$ is read from $L^0[I]$.
Consider each factor as an $L^1$-valued observation of its corresponding face.
By \eqref{eq:L1} the equality of the two product integrals is closed in this list of observations.
The reference $L^0$ is a hierarchy by Lemma~\ref{lem:enlarge}, and the entire-face laws at the witness are correct.
Lemma~\ref{lem:support} therefore transfers \eqref{eq:fresh} to the witness.
Applying this on countably many generating tests proves assertion 1.

The argument still holds when retaining an additional distinguished mark sampled from the old distinguished cell, with all auxiliary and residual seeds then drawn independently of the pair consisting of $L^0$ and that additional mark.
In that case \eqref{eq:fresh} also holds conditional on this mark and $L^0$.
\end{proof}

\subsection{The induction on the number of rows}\label{sec:induction}

There are two operations in the induction.
First we add a row with identity motion, coupling it to the old array through its stationary label.
Then we apply the next group action to the input of every face map.
The later cumulative motions are thereby multiplied by the newly inserted action, and the identity motion becomes the first motion in the enlarged tuple.
After the last genuine axis has been included, one more identity row records the original point.

Fix an idempotent $p\in\beta G$ and the data of Proposition~\ref{prop:idempotent}.
At an intermediate step $J$ indexes the moving rows of a suffix of the actions.
For example if the suffix starts at $j$, the motions are \[ T_j(g),\quad T_j(g)T_{j+1}(g),\quad\ldots,\quad T_j(g)\cdots T_k(g). \]
The exterior group is the direct product of the still unused earlier copies of $G$.
It acts by their commuting actions on $X$.
We maintain the following data.
\begin{enumerate}
\item A hierarchy $\rho$ on strict subsets of $J$, physical rows $\xi_i$ of law $\mu$ on the respective faces omitting $i$, and a witness $\omega$ on which all rows equal the same $x$.
\item A genuine compatible action of the exterior group on the entire faces, preserving both laws and acting on the rows by the given action.
\item Nonemptiness of the admissible class of Definition~\ref{def:admiss} for the prescribed rows and $p$.
\end{enumerate}
These data imply, for every product of bounded measurable row tests, \begin{equation}\label{eq:physical} \int \prod_{i\in J} f_i(\xi_i)\,d\rho =\pl_g\int\prod_{i\in J} f_i(R_i(g)x)\,d\mu(x). \end{equation}
Indeed use the admissible output law on the witness, replace each output test by the corresponding physical test at actual times with vanishing integrated error, and use the time projection.
For a single last row take $Z_\varnothing=x$, $\rho=\omega=\mu$, and the face map $T_k(g)$ at $g$.
The image of $p$ under this choice of face maps is admissible.

\subsubsection{Adjoining a row}

Fix an admissible idempotent with smallest stationary factor by Lemma~\ref{lem:min}, and retain its full label $D$ and witness trace $d$ from Proposition~\ref{prop:trace}.
Let \[ m_z=\law_\omega(x\mid d=z). \]
This uses the full latent label, which may contain extra information beyond the physical coordinates.
Take an old reference grid $O$ with indices $0,B$ as in Section~\ref{sec:lift}.
Add a new part $*$ and form the following law on the strict faces of $J\cup\{*\}$.
\begin{itemize}
\item For $I\subsetneq J$, the entire face at $I$ records $H_I$, the $D$-subarray with zeros allowed only in $I$.
\item For $I\subsetneq J$, the entire face at $I\cup\{*\}$ records the old grid $F_I$ on this subgrid and all the lower data.
At each such node add a sequence of independent uniform variables, independent also of everything already sampled.
They are included at containing faces.
\item The entire face at $J$ contains the label array with the origin label $D(O^0)$, and the new row $x_*$ drawn from $m_{D(O^0)}$ conditionally independently given the label.
\end{itemize}
For each entry one only needs to record the additional data beyond those already present at its strict parents.
Section~\ref{sub:split} proves that this is a hierarchy.
More explicitly, in order of size of $I$ first generate $H_I$ from smaller label fields, then $F_I$ over its strict predecessors and $H_I$, with the independent uniforms.
This factors the old reference law because the lower labels add no information to the corresponding lower old fields.
The order respects all inclusions.
At $J$ the origin label is already measurable in the smaller label fields, and the kernel for $x_*$ uses only that label.
Call the new law $\rho^+$.
The old physical rows are read at the origin from the old faces omitting their own part.
They now live on the faces which also contain $*$.
The new first row lives on the face omitting $*$.

Use the old witness at the origin and its common physical point $x$ as $x_*$ to define $\omega^+$.
Complete the grid by fresh $B$-nodes, use the old labels off the origin and put $d(O^0)$ at the origin.
Take the same independent uniforms.
Every face containing $*$ has its reference marginal because its distinguished nodes come from a single proper face, and all its other nodes are fresh.
The full face without $*$ also has its reference marginal.
Indeed by Proposition~\ref{prop:trace} the conditional law of the punctured labels given the old witness cell is the reference law over the traced label.
Hence the joint distribution of the entire label array and $x_*$ is exactly the required one by disintegration at $d$.
All the physical rows agree under $\omega^+$.

The entire previous exterior group acts on these data before we use the next axis.
Apply it diagonally on the old grid, by its factor action on every label, on $x_*$ by its physical action, and trivially on the independent uniforms.
Compatibility with the grid kernels follows by disintegration of the old invariant face laws.
Equivariance of the trace gives equivariance of $m_z$ by the old witness invariance.
Consequently both new laws are invariant and all the new face actions are compatible.

\begin{remark}[The first step]
For one moving row the old grid has only the common empty variable.
Its label generates the range of the ordinary weak idempotent projection of the last action.
Ignoring the independent uniforms, the construction gives a pair of independent draws over this common label, with the diagonal pair as witness.
In the next step the old label can already be a joint function of two rows.
The punctured array supplies the information needed to keep this joint label on the new unstarred face.
\end{remark}

\subsubsection{The joint output law with the new first row fixed}
\label{sub:fixedroot}

First seek the old physical motions on the old rows and the identity on $x_*$.
Keep all faces without $*$ fixed.
On the old data of the other faces use the output $W$ from Proposition~\ref{prop:lift}.
Every label of $W$ is the specified fixed label, including at the origin.
Under either input, \begin{equation}\label{eq:joint} \law(V^0,x_*)=\rho(dv)\,m_{D(v)}(dx_*). \end{equation}
For the reference law this follows by conditioning on the old cell, using $D(V^0)=D(O^0)$ and the independent sampling of the new first row.
For the witness it follows by \eqref{eq:entrance}, since $x_*$ is the old physical point and $m$ was defined from the witness.
In both cases the remaining nodes of $W$ are sampled freshly over $V^0$ even conditionally on $x_*$, by the last assertion in the proof of Proposition~\ref{prop:lift}.
Thus $(W,x_*)$ has exactly the new reference law on these data.
Take the outgoing uniform sequences to be independent fresh ones.
This gives the required whole limiting law under both inputs.

\subsubsection{Realizing the law by actual maps}\label{sub:implement}

We verify carefully that the preceding sampling rule proves nonemptiness in Definition~\ref{def:admiss}.
The issue is that the $L^0$-list and the conditional sampling functions were used in a limiting graph.
It suffices to realize any finite set of the defining requirements up to arbitrary positive error, with $g_s$ in any specified $p$-large set.
We detail this realization before making the change of first axis.

\begin{enumerate}
\item \emph{Choose names.}
Work first with indicator tests of finite partitions on entire faces.
For each tested restriction include its names also in the containing face's partition.
Include the requested physical names on their faces.
In the limiting experiment, these lists of names have compatible copies.
They have their reference joint law by Section~\ref{sub:fixedroot}.
At the old distinguished rows we can retain alongside them the actual old output names read via $S_s^I$ in the graph.
Include the necessary names in the enlarged lists or approximate them by fixed code cylinders in their proper face marginal.
Their agreement with the corresponding limiting row names follows from $W^0=V^0$.
The maps without $*$ will be kept equal to the identity.

\item \emph{Approximate the local samplers.}
For a face $I\cup\{*\}$ each output name in the limiting experiment is a measurable function of $L^0[I]$, the old subgrid $F_I$, and independent uniform variables assigned to subsets of $I$, including the ones used for the outgoing sequences.
Indeed the old output subgrid can be assembled from the local samplers of Proposition~\ref{prop:lift}, and the labels on this subgrid already agree.
Approximate this finite-valued function in probability by a function on finite partitions of the old data, finitely many bits of the marks, and finite partitions of finitely many uniforms.
One may use one predicted list per face.
The sum of the errors can be made arbitrarily small on both inputs, since all these local arguments have the same face marginal under both.
The true input has independent uniform sequences at the nodes with $*$, so use disjoint coordinates for the needed seeds and outgoing uniforms, using the same seeds when reading a given local variable on containing faces.
If any prescribed input names involve these sequences, one can first approximate them on finitely many coordinates and use unused coordinates.

\item \emph{Pass to a time.}
Use the actual local bits $L_{I,s}$ in these finite functions.
Their finite joint statistics with the fixed old input tests converge along $q$ to the ones used above, for both input laws.
To justify this also for the old auxiliary data, condition any bounded fixed input test on the old origin cell.
The auxiliary and new first-row kernels, given that cell, are fixed in each input experiment.
The moving list uses only the old origin cell.
Thus the resulting bounded weight is allowed in the original graph limits, by approximation in the fixed input law.
In particular, for a fixed bounded input weight $h$ and a cylinder test $a$ of the marks, the integral at time $s$ is \[ \int a(L_s^0(o))\,\E[h\mid O^0=o]\,d\lambda(o), \] where $\lambda$ is $\rho$ or $\omega$ according to the experiment.
The bracketed conditional mean is fixed as $s$ varies.
The finite statistics are sums of terms of this form.
The same argument applies with the additional old output row names in the list.
Consequently, for $q$-many $s$, the predicted names have the required joint statistics up to arbitrarily small error.
The copies of each tested restriction agree except on sets of arbitrarily small measure.
Their physical names agree with the actual old output names up to the same kind of error, and these in turn agree with the prescribed $R_i(g_s)$-names by old admissibility.
We can impose the condition on $g_s$ at the same time.

\item \emph{Correct the face maps.}
For each entire face containing $*$, the predicted partition name has probabilities arbitrarily close to its required probabilities.
On this atomless input face retain in each predicted class a subset of measure the smaller of its mass and the target mass.
Allocate the remaining mass to the deficits.
The change costs at most the total variation distance of these two finite laws.
On each resulting class map to the corresponding true output atom with its normalized reference measure.
This is possible by atomlessness and standardness, disregarding null classes.
The resulting map preserves the entire-face law exactly.
The same cost is paid on witness input because its face marginal is identical.
The finite list of corrected maps therefore has the required output, compatibility, and row estimates by a union bound.
For clarity, suppose there are $N$ faces to correct and the joint vector of all predicted names, including the old actual row names, is within $\eta$ in total variation of its target under each input.
Every single predicted face then costs at most $\eta$ to correct.
After the corrections the joint vector is within $(N+1)\eta$ of its target under either input, since all corrections can be compared on the input space itself.
The prescribed physical names introduce only the additional old comparison error, which can also be made arbitrarily small.
In particular each tested indicator discrepancy has squared $L^2$ norm bounded by the corresponding mismatch probability.
This suffices for admissibility, which tests compatibility in the limit.
\end{enumerate}

Bounded measurable tests reduce to such partition names by simple approximation.
Errors for entire-face tests are controlled by the fixed face marginals after the correction, and the actual physical motions also preserve $\mu$.
Arbitrarily fine simultaneous realization gives an ultrafilter by the finite intersection property.
In particular the admissible class is nonempty for the row list with identity first.

\subsubsection{Using the next axis}

If an earlier axis $U$ is to be prepended, precompose every realized face map by the genuine diagonal $U_{g_s}$ on its input face.
Since this preserves both new laws exactly, the output and restriction estimates are unchanged.
On the old rows the physical comparisons now give $R_i(g_s)U_{g_s}$, and on the new row they give $U_{g_s}$.
These are precisely the new cumulative motions by cross-commutation.
This order uses the old estimates on fixed tests after a change of input variable.
The unused earlier axes still satisfy the exterior assumptions.
At the next step apply Lemma~\ref{lem:min} anew.

This proves the induction.
Once all $k$ moving rows have been obtained, prepend the identity as first row, stopping with the construction of Section~\ref{sub:fixedroot} and its realization.
By \eqref{eq:physical} the resulting reference law of the physical rows is the prescribed $p$-limit including the original point.
Under the witness every row lies in $A$ simultaneously with probability $\mu(A)>0$.
Each of these predicates is on a proper face.
Lemma~\ref{lem:support} gives positive reference probability, which is $\pl_g c_A(g)$.

\appendix
\section{A lower bound from simplex removal}\label{sec:simplex}

We obtain a lower bound on the return threshold from the partite simplex removal problem of uniformity $k$.

Let $J=\{0,\ldots,k\}$.
In a finite $k$-uniform hypergraph $H$ with one vertex class of size $n$ for each $j\in J$, allow only edges meeting $k$ distinct classes.
A simplex is a tuple of vertices, one from each class, with all $k+1$ edges present.
Put \[ t(H)=\frac{\#\{\text{simplices}\}}{n^{k+1}},\qquad d(H)=\frac{\min\{\#\text{edges deleted to destroy all simplices}\}}{n^k}. \]
Thus $0\le d(H)\le 1$, by deleting one edge type.
Define \[ R_k(u)=\inf_{H:\ d(H)\ge u} t(H),\qquad B_k(v)=\sup_{a\ge0}\left\{av+\inf_H\big(t(H)-a d(H)\big)\right\}. \]
The hypergraphs in both formulas range over all positive $n$.
The second function is the supremum of the nondecreasing affine lower bounds provided by all these finite examples.

\begin{proposition}\label{prop:quant}
For $\mu(A)\ge\delta>0$ and every idempotent $p$ as in Proposition~\ref{prop:idempotent}, \[ \pl_g c_A(g)\ \ge\ B_k(\delta)\ \ge\ \frac{\delta}{2-\delta}R_k(\delta/2)>0 . \]
In particular every $0<b<B_k(\delta)$ is admissible as a strict return threshold in Theorem~\ref{thm:main} with some $r=r(k,\delta,b)$.
\end{proposition}

\begin{proof}
\emph{Positivity of the finite removal modulus.}
Here is a proof from Lemmas~\ref{lem:support} and~\ref{lem:enlarge} alone.
The support lemma still applies when each specified marginal of the other law is only absolutely continuous with respect to the reference marginal.
Indeed the posterior lift then gives locally absolutely continuous seed laws, which suffice for the same differentiation proof.

Suppose $d(H)\ge u>0$ along a sequence with $t(H)\to0$.
A maximal edge-disjoint packing of simplices has at least $u n^k/(k+1)$ members because deleting all their edges destroys every simplex.
Encode each vertex by a bin of length $1/n$ in its class's unit interval.
Besides independent uniforms, consider the law obtained by choosing a packed simplex uniformly and sampling independently inside its bins.
Every $k$-vertex marginal is dominated by $(k+1)/u$ times product law, since a given edge occurs at most once in the packing.

Use a fixed hierarchy with independent singleton uniforms and all other nodes constant.
Apply Lemma~\ref{lem:enlarge} along a free ultrafilter on the sequence to the edge indicators as moving bits on the $k$-faces.
The enlargement lemma uses no semigroup property.
The marked packing law has a simultaneous cylinder limit, with the same marginal domination on each entire $k$-face, first on cylinders and then by a monotone class argument.
The intersection of the edge events in the limit has packing probability one and reference probability zero, contrary to the support lemma in its absolutely continuous form.
Thus $R_k(u)>0$.

\emph{Encoding all nonempty seeds at vertices.}
Use the final hierarchy of Section~\ref{sec:induction}, and lift both laws to the independent-seed model of Lemma~\ref{lem:support}.
Write the seeds as $U_I$, $I\subsetneq J$, uniform on $\mathbb T=\mathbb R/\mathbb Z$ under reference measure.
Condition on $U_\varnothing=c$.
For almost every $c$, each family \[ (U_I)_{\varnothing\ne I\subseteq J\setminus\{i\}} \] still has product uniform law under the conditional witness, by equality of the entire-face marginals including $U_\varnothing$.
Let $\alpha(c)$ be the conditional witness probability of simultaneous success.
We have $\int\alpha(c)\,dc=\mu(A)$.

For each nonempty $I\subsetneq J$ split $U_I$ into shares $(Y_{I,j})_{j\in I}$ with \[ \sum_{j\in I}Y_{I,j}=U_I\quad\text{in }\mathbb T . \]
Given all seeds, sample uniformly on each such fibre, independently across $I$.
This is realized by taking all but one share independently uniform and solving for the last.
Put $Y_j=(Y_{I,j})_{I\ni j}$.
Under the reference law the $Y_j$'s are independent with product Haar laws.
Under the witness, deleting any one $Y_i$ leaves the same product law.
Indeed for $I\ni i$ the visible shares have product Haar law independent of the seeds, since a proper sublist of shares has that law for every prescribed sum.
For $I\not\ni i$ the complete sums are jointly independent uniforms by the displayed marginal assertion.
Integrating their independent fibre laws gives product Haar on all remaining shares.
This argument also covers singleton shares.

For fixed $c$, row $i$ now tests an event on the $k$ vertices $(Y_j)_{j\ne i}$, since all its required seeds can be recovered there.
Write $t_c$ for the reference probability of simultaneous success at this $c$.
Approximate each of the $k+1$ events by unions of boxes in equal-mass finite partitions of the vertex spaces, with total error less than $\eta$ in their respective product marginals.
Dyadic partitions and common refinements give equal class sizes.
The resulting hypergraph satisfies \[ t(H)\le t_c+\eta,\qquad d(H)\ge\alpha(c)-\eta . \]
For the second inequality the witness gives the approximating simplex probability at least $\alpha(c)-\eta$, and each deleted edge costs at most $1/n^k$ of that probability by its exact marginal.
No measurable choice of approximating graphs in $c$ is required.

For each fixed $a\ge0$, let $\eta$ decrease to zero to obtain $t_c\ge a\alpha(c)+\inf_H(t(H)-a d(H))$.
Integrating and then taking the supremum proves the first bound.
For $0<u<\delta$, the line \[ v\longmapsto R_k(u)\frac{v-u}{1-u} \] lies below every finite example by the cases $d(H)<u$ and $d(H)\ge u$.
Set $u=\delta/2$.
For $b<B_k(\delta)$, the idempotent bound gives a product whose return exceeds $b$ on each infinite list.
In the finite subcover argument of Section~\ref{sec:finite}, use the open sets $c_{A_0}^\nu(w)>b$ to obtain the claimed finite rank.
To obtain the positive-density conclusion, choose
$b<t<B_k(\delta)$. The preceding argument shows that
$N_t$ is $\IP_q^*$ for some $q=q(k,\delta,t)$.
Proposition~\ref{prop:translate-density}, applied with
$F=\{e\}$, then gives $\dmp^G(N_b)\ge 2^{1-q}>0$.
\end{proof}

For $k=1$ the two class densities $s,t$ give $d(H)=\min(s,t)$ and $t(H)=st$.
Tangents to $v^2$ and equal rational class densities therefore give $B_1(v)=v^2$.
The rank $r$ is obtained by compactness.

\section*{Acknowledgment}
OpenAI ChatGPT and Codex assisted with proof exploration, drafting and preparation of the manuscript.

\end{document}